\documentclass[11pt,reqno]{amsart}
\usepackage[a4paper,textwidth=163mm,textheight=242mm,centering]{geometry}
\usepackage{amsmath,amssymb,amsthm,lmodern}
\usepackage[expansion=false]{microtype}
\usepackage{xcolor,booktabs,graphicx}
\definecolor{ink}{RGB}{12,67,101}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink]{hyperref}
\hypersetup{pdftitle={A sharp global bound for the product of all elements of a finite group in random order},pdfauthor={convariance}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\numberwithin{equation}{section}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\SO}{\mathrm{SO}}
\newcommand{\SU}{\mathrm{SU}}
\newcommand{\UU}{\mathrm{U}}
\newcommand{\Z}{\mathbb Z}
\newcommand{\ind}{\mathbf{1}}
\newcommand{\Vp}{\mathcal V}
\newcommand{\Ap}{\mathcal A}
\newcommand{\F}{\mathbb F}

\newcommand{\End}{\operatorname{End}}
\newcommand{\cyc}{\mathrm C}
\newcommand{\Vn}{V(n)}
\newcommand{\An}{A(n)}
\newcommand{\Wn}{W(n)}
\newcommand{\dn}{D_{\max}(n)}
\newcommand{\err}{\mathcal E_n}

\definecolor{teal}{HTML}{006B69}
\title[Random products of all elements of a finite group]{A sharp global bound for the product of all elements of a finite group in random order}
\author{convariance}
\date{21 December 2026}
\begin{document}
\begin{abstract}
Multiply all elements of a finite group of order $n$ once each in uniformly random order.
We determine the least constant $C_*$ for which the largest absolute pointwise deviation
from uniformity on the allowed coset is at most $C_*3^{-3n/8}$.
The constant is rational and equals $2.02194542914471267\ldots$.
Exactly four groups up to isomorphism attain equality, all of order $144$,
and the identity is the unique maximizing point in each.
We also determine the maximum at every order divisible by eight.
Along multiples of $24$, the normalized maximum has an expansion to all orders
beginning with $2+6/n-276/n^2$.
The proof isolates two types of degree-two representations, bounds the remaining
Fourier contributions uniformly and reduces the global comparison to exact rational arithmetic.
The Lean~4 kernel verifies the sharp global bound and all equality cases,
including the finite computations.
\end{abstract}
\maketitle
\raggedbottom
\section{The distribution and its extremal deviation}
Let $G$ be a finite group of order $n$, $H=[G,G]$, $h=|H|$, and
$\pi:G\to G/H$ the quotient map. Choose a uniform random ordering
$(X_1,\ldots,X_n)$ of the elements of $G$. Put
\[
 Y=X_1\cdots X_n,\qquad p_G(y)=\Prob(Y=y),\qquad
 C=\pi^{-1}\left(\prod_{g\in G}\pi(g)\right).
\]
The product in the quotient is independent of the order.
The theorem of D\'enes and Hermann \cite{dh} states that every value
in $C$ occurs, as also recorded in \cite[Theorem 4]{pula}.
Ostrov \cite{mo} asked in addition how often each value occurs.
For $y\in C$, the multiplicity is $n!p_G(y)$. We bound its deviation from
$n!/h$ uniformly in both $G$ and $y$. This addresses the extremal aspect
of the multiplicity question without giving a separate exact formula
for each multiplicity in every group. The probabilities can differ
even for the two admissible products in the quaternion group of
order eight, where they are $7/15$ and $8/15$.

We measure the deviation by
\[
 D(G)=\max_{y\in C}|p_G(y)-1/h|,\qquad
 \dn=\max_{|G|=n}D(G),\qquad \theta=3^{-3/8}.
\]
This is absolute error at a single point, maximized over the coset.
Both measures vanish off $C$. Implied constants are absolute unless a dependence is indicated.

\medskip
\noindent\textbf{Global theorem.}
For every finite group,
\[
  D(G)\le C_*\,\theta^n,\qquad C_*=2.02194542914471267357\ldots .
\]
Equality holds precisely when $n=144$, $h=8$ and $G$ has an irreducible
complex representation of degree two with projective image $A_4$.
There are four isomorphism classes, described in Appendix~\ref{part0}.
For every other order, $\theta^{-n}D(G)<2.021551$.

The global optimum differs from the limiting optimum. We first establish
the asymptotic bounds, then make the estimates effective in Appendices A--F.
Appendix G gives the full expansion.
\begin{theorem}\label{th:sharp}
As $n\to\infty$,
\begin{align}
 D(G)&\le 2\theta^n\left(1+\frac3n+O(n^{-2})\right),\label{eq:universal}\\
 \dn&=2\theta^n\left(1+\frac3n+O(n^{-2})\right)
                        &&(24\mid n).\label{eq:sharp}
\end{align}
The second line is attained by the binary tetrahedral group times
any abelian group of order $n/24$. In particular
\[
 \limsup_{|G|\to\infty}\theta^{-|G|}D(G)=2,\qquad
 \limsup_{n\to\infty} n\big(\theta^{-n}\dn-2\big)=6.
\]
\end{theorem}
Thus the exponential rate and the leading constant are optimal
simultaneously. The inequality with $2\theta^n$ alone fails at
arbitrarily large orders. For each $y\in C$ the multiplicity is
$(n!/h)(1+O(h\theta^n))$.

\subsection{Where the bias comes from}
Write $\cyc_j$ for the cyclic group of order $j$. We use one unitary
representative of each complex irreducible isomorphism class. For $\rho$ of degree two, write $K_\rho$ for
its projective image, the image modulo scalar matrices.
Let $\Vp,\Ap$ consist of those $\rho$ with $K_\rho$ isomorphic to
the Klein four-group $V_4$ and the alternating group $A_4$, respectively.
Their Plancherel masses are
\[
 w_V=4|\Vp|/n,\qquad w_A=4|\Ap|/n .
\]
Write $\err=n\theta^n e^{-n/1728}$.
\begin{theorem}\label{th:mass}
There are positive quantities $\Vn$ for $8\mid n$ and $\An$ for
$24\mid n$, independent of $G$, such that
\begin{align}
 D(G)&=w_V\Vn+w_A\An+O(\err),\label{eq:mass}\\
 \Vn&=2\theta^n\left(1-\frac8{9n}+O(n^{-2})\right),\label{eq:Vas}\\
 \An&=4\theta^n\left(1+\frac3n+O(n^{-2})\right).\label{eq:Aas}
\end{align}
Terms for absent types are omitted. A nonempty $\Vp$ requires
$8\mid n$ and a nonempty $\Ap$ requires $24\mid n$.
If either is present, $C=H$ and
\begin{equation}\label{eq:sign}
 p_G(1)-1/h=(-1)^{n/8}D(G)+O(\err).
\end{equation}
If $\Ap$ is nonempty then $w_V+w_A\le1/2$.
\end{theorem}
In particular the error saves a further exponential factor when
$8\nmid n$. The proof uses a trace coefficient for each representation.
In degree two the key quantity is a logarithmic energy on the sphere.
The regular tetrahedron determines the exponential scale. An integral
near the eight vertices of two opposite tetrahedra and a
restriction on the simultaneous representation masses determine the
constants. Section~\ref{sec:extremal} gives the exact maximum and an
equality criterion for all sufficiently large $n$ divisible by eight.

\subsection{Relation to interleaved mixing}
One can deduce exponential decay for some groups from Derksen and
Viola \cite[eqs.~(1)--(2)]{dv}. For nonabelian $G$ let $d_0$ be the
smallest nonlinear degree and put $t=\lfloor n/2\rfloor$.
If $n$ is odd, reveal the last entry first. Condition on the set
of entries in odd positions among the first $2t$ entries.
The odd and even rows are then independent uniform orders of their
respective sets, each of density $t!/n^t$ in $G^t$.
After the final translation, the one-dimensional terms in Fourier
inversion give the uniform law on $C$. Restricting the Cauchy--Schwarz
and Plancherel bounds in \cite{dv} to the nonlinear terms gives
\[
 D(G)\le \frac{d_0^{1-t}}{n}\frac{n^t}{t!}.
\]
This yields exponential decay for $d_0\ge6$, since $2e<6$.
The small degrees excluded by this application include both families
in \eqref{eq:mass}.

Another comparison concerns a single representation of degree $d$.
Theorem~6.1 of Eberhard, Manners and Mrazovi\'c \cite{emm}, in the
case $k=1$, $a_1=n$ stated just after that theorem, gives
\[
 \|M\|_{\rm HS}^2\le d^{-n}\binom{n+d^2-1}{n},\qquad
 M=\E\bigotimes_{i=1}^n\rho(X_i).
\]
Here we have divided their Fourier coefficient of the set of
bijections by its density $n!/n^n$. If $Q$ is the average of the
operators permuting tensor factors by $n$-cycles, then
$\tr(MQ)=\E\chi_\rho(Y)$. Indeed contraction along a cycle gives
the trace of a product in that order. Moreover,
\[
 \|Q\|_{\rm HS}^2=\E_{\alpha,\beta} d^{\#\mathrm{cycles}(\alpha^{-1}\beta)}
 \le n \E_{\sigma\in S_n}d^{\#\mathrm{cycles}(\sigma)}
 =n\binom{n+d-1}{n}.
\]
The cycles $\alpha,\beta$ are independent and uniform. For fixed
$\alpha$ their quotient is uniform on a set of density $1/n$.
The last equality follows by inserting one letter at a time.
Cauchy--Schwarz therefore gives, for fixed $d$, a polynomial in $n$
times $d^{-n/2}$ as an upper bound for $|\E\chi_\rho(Y)|$.
In fact this gives a uniform $O(n^{11/2}3^{-n/2})$ bound for
$d\ge3$. For $3\le d\le12$ the two binomial coefficients under
the square root give $O_d(n^{(d^2+d-1)/2})$ including the factor
$n$, and $d>3$ has exponential slack. For $13\le d\le\sqrt n$,
the first binomial coefficient is at most $4^n$ and the second is
$\exp(O(\sqrt n\log n))$. Now $2/\sqrt{13}<1/\sqrt3$.
We give a direct bound with a smaller polynomial factor below.
At $d=2$ the base $2^{-1/2}$ exceeds $\theta$.

\section{From an ordering to a matrix integral}\label{sec:trace}
We use the elementary character theory of finite groups \cite{serre}.
The law of $Y$ is central, since simultaneous conjugation permutes
the orderings. Schur's lemma gives $\E\rho(Y)=b_\rho I_d$, where
$b_\rho=d^{-1}\E\chi_\rho(Y)$. The linear characters contribute
the uniform measure on $C$ by orthogonality in $G/H$. Hence
\begin{equation}\label{eq:fourier}
 p_G(y)-\frac{\ind_C(y)}h
 =\frac1n\sum_{\rho:\,d_\rho\ge2}d_\rho b_\rho\overline{\chi_\rho(y)} .
\end{equation}
For commuting variables $z_g$ set $B=\sum_{g\in G}z_g\rho(g)$
and $z_G=\prod_g z_g$. Retaining words that use every letter gives
\begin{equation}\label{eq:polar}
 b_\rho=\frac{[z_G]\tr(B^n)}{d\,n!}.
\end{equation}
This coefficient formula is exact. We use it to estimate the
small bias rather than as an efficient enumeration algorithm.

Write $e_j,h_j$ for the elementary and complete homogeneous
symmetric polynomials of the eigenvalues. Let $\mu$ be uniform
probability on the complex unit sphere in $\mathbb C^d$. We use
\begin{align}
 \tr(B^n)&=\sum_{j=0}^{d-1}(-1)^j(d-j)e_j(B)h_{n-j}(B),
       \label{eq:trace}\\
 h_m(B)&=\binom{m+d-1}{d-1}\int (u^*Bu)^m\,d\mu(u).
       \label{eq:sym}
\end{align}
For \eqref{eq:trace}, compare coefficients after multiplying
$\tr((I-tB)^{-1})$ by $\det(I-tB)$.
Identity \eqref{eq:sym} is the numerical shadow moment formula of
Dunkl et al.\ \cite[Proposition 5.1]{shadow}. To recall its proof,
triangularize $B$ unitarily. The phases of the coordinates eliminate
any term using a strictly upper triangular entry, by considering the
smallest row index of such an entry. The squared moduli are uniform
on the simplex. Its normalized moments for exponents $m_i$ summing
to $m$ are $(d-1)!\prod_i m_i!/(m+d-1)!$, which proves the formula.

\begin{lemma}\label{lem:high}
Uniformly for $d\ge3$ one has $|b_\rho|=O(n^2\,3^{-n/2})$.
\end{lemma}
\begin{proof}
Set $a_g=u^*\rho(g)u$. Schur orthogonality gives
$\sum_g |a_g|^2=n/d$. For any set $J$ of $j<d$ letters,
\[
 \prod_{g\notin J}|a_g|
 \le\left(\frac{n}{d(n-j)}\right)^{(n-j)/2}
 \le d^{-n/2}(ed)^{j/2}.
\]
The coefficient of $\prod_{g\in J} z_g$ in $e_j(B)$ has modulus at most
$\binom dj j!$, by multilinearity of principal minors and Hadamard's
inequality. The complementary coefficient in \eqref{eq:sym} carries
a factor $(n-j)!$. In \eqref{eq:polar} the factorials cancel on
summing over $\binom nj$ choices of $J$. Thus
\begin{equation}\label{eq:allhigh}
 |b_\rho|\le\binom{n+d-1}{d-1}(1+\sqrt{ed})^d\,d^{-n/2}.
\end{equation}
This proves the result for $d=3$. For $4\le d\le\sqrt n$ the
prefactor is $\exp(O(\sqrt n\log n))$, absorbed by the gap
between $2^{-n}$ and $3^{-n/2}$.
\end{proof}

In degree two \eqref{eq:polar}--\eqref{eq:sym} reduce to
\begin{equation}\label{eq:d2}
 b_\rho=(n+1)\int\prod_g a_g\,d\mu
  -\frac12\sum_g\tr(\rho(g))\int\prod_{h\ne g}a_h\,d\mu .
\end{equation}
Controlling the second term requires a bound that remains valid
after deleting one factor, even when that factor is zero.

\section{Degree two and a logarithmic energy on the sphere}
Use the matrices
\[
 \sigma_1=\begin{pmatrix}0&1\\1&0\end{pmatrix},\qquad
 \sigma_2=\begin{pmatrix}0&-i\\i&0\end{pmatrix},\qquad
 \sigma_3=\begin{pmatrix}1&0\\0&-1\end{pmatrix}
\]
as an orthonormal basis of the traceless Hermitian matrices for
$\langle A,B\rangle=\tr(AB)/2$.
Write $uu^*=(I+v\cdot\sigma)/2$ with $v\in S^2$.
Conjugation by unitary matrices gives rotations of this space
with kernel the scalars. All rotations occur in the action of $\UU(2)$, since
$\cos(t)I+i\sin(t)\,w\cdot\sigma$ for a unit $w$ gives a rotation
about $w$ through angle $2t$ up to orientation, by the Pauli matrix identities.
Consequently $v$ is uniform on $S^2$. Write $K=K_\rho\le\SO(3)$ and
$R_g$ for the rotation associated to $\rho(g)$. Then
\[
 |a_g|^2=x_{R_g}(v),\qquad x_R(v)=\frac{1+v\cdot Rv}{2},\qquad
 F(v)=\frac12\E_R\log x_R(v),
\]
where $R$ is uniform on $K$ and $\log0=-\infty$.
No nonzero vector is fixed by $K$, since its Hermitian matrix
would commute with $\rho(G)$.

Put $T=v\cdot Rv$, $x=(1+T)/2$. Then $\E Rv=0$ and $\E x=1/2$.
With $M=\E(Rv)(Rv)^\mathsf{T}$ and $R'$ an independent copy,
\[
 \E T^2=\E\big((Rv)\cdot(R'v)\big)^2=\tr M^2\ge1/3,
 \qquad \E x^2\ge1/3 .
\]

The bound $F(v)\le\log\theta$ itself follows from the energy
minimization theorem of Bilyk et al.\ \cite[Definition 3.5 and
Theorem 3.7]{energy}. Indeed $T$ has the inner-product law of
two independent points of the orbit with uniform weights.
For $0<\epsilon<1$ take
$f_\epsilon(t)=-\log(x+\epsilon)+x/\epsilon+1$, where $x=(1+t)/2$.
The function and its first two derivatives are nonnegative on
$[-1,1]$, with negative third derivative. The regular tetrahedron
is a tight spherical $2$-design, and the affine part has the same
average on all centered measures. Comparing with it and letting
$\epsilon\downarrow0$ gives $2F(v)\le(3/4)\log(1/3)$.
We give the quantitative interpolation argument here to obtain a
uniform strict gap with one deletion.

\begin{lemma}\label{lem:strict}
If $K$ is neither $V_4$ nor $A_4$ up to isomorphism, then for
$|J|\le1$,
\[
 \prod_{g\notin J}|a_g|\ll\theta^n e^{-n/1728}.
\]
In particular $|b_\rho|\ll\err$ for these representations.
\end{lemma}
\begin{proof}
For $0\le x\le1$ set
\begin{align*}
 P(x)&=-\log 3+3(x-1/3)+\tfrac94(\log 3-2)(x-1/3)^2,\\
 U(x)&=P(x)-\tfrac13(1-x)(x-1/3)^2 .
\end{align*}
The quadratic $P$ interpolates $\log x$ at $1/3$ with multiplicity
two and at $1$. The interpolation remainder gives
$P(x)-\log x=(1-x)(x-1/3)^2/(3\xi^3)$ with $0<\xi\le1$
for positive $x$ away from the nodes. Thus $\log x\le U(x)\le P(x)$.
Using the negative quadratic coefficient and the moment bounds gives
\begin{equation}\label{eq:gap}
 F(v)\le\tfrac12\E U(x)
 \le\log\theta-\frac{1+3\E T^2-9\E T^3}{432}\le\log\theta .
\end{equation}
The last inequality also follows directly from the nonnegative
correction $P-U$. Equality requires all $x_R(v)$ to be $1$ or $1/3$.
The distinct orbit points then have pairwise inner product $-1/3$.
Their centroid is zero, so they form a regular tetrahedron.

We next prove a uniform strict inequality outside the two exceptional types.
If $K$ has a rotation of order at least four, consider
$f(w)=\E(w\cdot Rv)^3$. This invariant homogeneous cubic is harmonic
since $\Delta f=6w\cdot\E Rv=0$. On any circle of latitude about
the rotation axis its angular frequencies have magnitude at most
three. Invariance forces all nonzero frequencies to vanish.
Writing the axis as the $z$-axis, an axially invariant harmonic cubic
on $S^2$ has the form $c(5z^3-3z)$. This follows by taking the
Laplacian of $a z^3+bz(x^2+y^2)$. If $c\ne0$ there is a unique
maximizing pole, a fixed vector of $K$. Hence $\E T^3=f(v)=0$.

Otherwise all nonidentity rotations have order two or three.
Count the poles of the nonidentity rotations by their
orbits. Their stabilizer orders $m_i$ are two or three since a finite group of rotations
fixing a point is cyclic. Counting incidences gives
$\sum_i(1-1/m_i)=2-2/|K|$. The group has at least four elements,
and two orbits would force both stabilizers to equal $K$.
The possible lists are $(2,2,2),(2,2,3),(2,3,3)$, giving respectively
$|K|=4,6,12$. The first is $V_4$. In the last case the action on a
four-point orbit is faithful, hence $K\simeq A_4$.
In the order-six case a two-point orbit gives opposite poles.
There is a third-turn about this axis and a half-turn exchanging the
poles. Take the latter axis to have azimuth zero. With $p=v_z^2$
and $\phi$ the azimuth of $v$ (arbitrary at a pole), the six possible inner products are
\[
 p+(1-p)\cos(2j\pi/3),\qquad -p+(1-p)\cos(2\phi-2j\pi/3),
      \qquad j=0,1,2.
\]
They give $\E T^2=p^2+(1-p)^2/2$ and
$\E T^3=(1-p)^3(1+\cos6\phi)/8$.
Thus $1+3\E T^2-9\E T^3$ is at least
$(1+15p-9p^2+9p^3)/4\ge1/4$.

For every noncritical $K$, \eqref{eq:gap} now gives
$\tfrac12\E U(x)\le\log\theta-1/1728$.
For products missing one factor, boundedness of $U$ gives
\[
 \log\left|\prod_{h\ne g}a_h\right|
 \le n(\log\theta-1/1728)+\tfrac12\|U\|_{\infty,[0,1]} .
\]
This and \eqref{eq:d2} prove the lemma.
\end{proof}

\section{The two exceptional projective images}\label{sec:tetra}
\subsection{Fixing the sign}
Suppose now that $K$ is $V_4$ or $A_4$. The three nonidentity elements
of a Klein four-subgroup are half-turns about mutually perpendicular axes.
Use these as coordinate axes. For $A_4$ they are permuted cyclically by
each element of order three. The resulting group consists of the twelve
signed permutation matrices with even permutation and an even number
of sign changes. We may therefore choose lifts $s_R$ in $\SU(2)$ as
\[
 I,\quad i\sigma_1,\quad i\sigma_2,\quad i\sigma_3,\qquad
 \frac{I+i\epsilon\cdot\sigma}{2}\quad(\epsilon\in\{-1,1\}^3),
\]
omitting the last eight for $V_4$. The lifts of two perpendicular
half-turns anticommute. Hence $-I\in\rho(H)$, so $h$ is even. In the quotient each value occurs $h$ times.
The product of all elements of an abelian group squares to one by
inversion, whence $C=H$.

Let $Z=\{\lambda\in\UU(1):\lambda I\in\rho(G)\}$,
$f=|\ker\rho|$, $q=n/|K|=f|Z|$. Thus $q$ is even.
Over each $R$ the matrices are $\lambda_R\zeta s_R$ for $\zeta\in Z$,
each repeated $f$ times. Since $s_Rs_S=\pm s_{RS}$ and $-1\in Z$,
$R\mapsto\lambda_R Z$ is a homomorphism to $\UU(1)/Z$.
The product of all elements maps to the identity in the abelianization
of both $V_4$ and $A_4$. In the latter case the abelianization is
cyclic of order three with each image occurring four times.
It follows that $\prod_R\lambda_R\in Z$. The product of all scalar
factors is
\[
  \left(\prod_R\lambda_R\right)^q
     \left(\prod_{\zeta\in Z}\zeta\right)^{f|K|}=1.
\]
This covers scalar twists as well as nonfaithful representations.

Take one sign vector from each antipodal pair and call the resulting
set $E$. Define
\[
 D_0(v)=\prod_{\epsilon\in E}\frac{1+(\epsilon\cdot v)^2}{4},
 \qquad L(v)=\sum_{j=1}^3 \log|v_j|.
\]
The product of all $a_g$ is $(-iv_1v_2v_3)^q$ for $V_4$ and
$(-iv_1v_2v_3 D_0(v))^q$ for $A_4$, in either case
$(-1)^{q/2}\exp(nF(v))$. In \eqref{eq:d2} the half-turns have trace
zero and all the other factors are nonvanishing. For each third-turn lift the ratio of half its trace to its
matrix element is $(1+i\epsilon\cdot v)^{-1}$. Combining conjugate
pairs yields
\begin{align}
 b_\rho&=(-1)^{q/2}
 \int_{S^2}(1+nB_0(v))\exp(nF(v))\,\frac{dS}{4\pi},
     \label{eq:critical}\\
 (F,B_0)&=(L/4,3/4)\qquad(K=V_4),\notag\\
 F&=(L+\log D_0)/12,\quad
 B_0=1-\frac1{12}\left(1+\sum_{\epsilon\in\{-1,1\}^3}
       \frac1{1+(\epsilon\cdot v)^2}\right)\quad(K=A_4).\notag
\end{align}
At zero overlaps the identity follows by continuity.
In particular $B_0\ge1/4$ in both cases. The sign is exactly
$(-1)^{n/8}$, since $n/8$ and $n/24$ have the same parity when
$24\mid n$.

Define $\Vn$ and $\An$ by the positive integrals in
\eqref{eq:critical} for $K\simeq V_4$ and $K\simeq A_4$, respectively.
By evenness of $q$, the corresponding order is divisible by eight
or twenty-four, respectively.

\subsection{Computing the first correction}
We evaluate both integrals on a single simplex. Its center represents
all eight maxima on the sphere, which avoids separate local charts.
Set
\[
 x_i=v_i^2,\quad \delta_i=x_i-1/3,\quad
 S=\sum_i\delta_i^2,\quad T=\delta_1\delta_2\delta_3,\quad
 P=27x_1x_2x_3,\quad D_*=27D_0(v).
\]
Here $S,T,P$ are local notation in this subsection.
Write $p=\sum_{i<j}x_ix_j$ and $s=x_1x_2x_3$. Direct multiplication gives
\[
 Q(a)=\prod_{\epsilon\in E}\left(a+\frac{(\epsilon\cdot v)^2-1}{2}\right)
      =(a^2-p)^2+8as-4s.
\]
Indeed the shifts of $a$ are the four signed sums of
$v_1v_2,v_1v_3,v_2v_3$ with an even number of minus signs.
Thus $D_0=Q(1)/16$, and the eight-term sum in $B_0$ is
$Q'(1)/Q(1)$. Since $p=1/3-S/2$ and $s=1/27-S/6+T$,
\begin{align}
 P&=1-\tfrac92 S+27T,\qquad
 D_*=1+\tfrac{27}4T+\tfrac{27}{64}S^2,\label{eq:polys}\\
 B_0&=\tfrac12-\tfrac3{32}S+O(|\delta|^3)\qquad(K\simeq A_4).
 \label{eq:amp}
\end{align}
The three half-turns give overlaps $x_i$ after squaring the moduli.
At a maximum of value $\log\theta$ the interpolation test requires
$x_i\in\{1/3,1\}$ for each $i$. Thus $x_i=1/3$ for all $i$.
Conversely this point gives the required value in both cases by
\eqref{eq:polys}.

The squares of the coordinates of a uniform point on $S^2$ have
Dirichlet law with all three parameters $1/2$, by normalizing three
independent real Gaussians. The density relative to $dx_1\,dx_2$ is
$(2\pi\sqrt{s})^{-1}$. For Euclidean area $dA$ on the plane
$\sum\delta_i=0$ the law is $(3/(2\pi))P^{-1/2}dA$.
Write $\Delta$ for the translated simplex. Formula \eqref{eq:critical}
takes the form
\[
 \frac{|b_\rho|}{\theta^n}
   =\frac{3c_Kq}{2\pi}\int_\Delta e^{q\Phi(\delta)}
                  U(\delta,q)\,dA(\delta),
 \qquad
 \begin{array}{c|c|c|c}
 K&c_K&\Phi&U\\\hline
 V_4&3&\frac12\log P&(1+1/(3q))P^{-1/2}\\
 A_4&6&\frac12\log P+\log D_*&(2B_0+1/(6q))P^{-1/2}
 \end{array}
\]
where $q=n/|K|$. Near the origin,
\[
 \Phi=-\tfrac94 S+\alpha T+\beta S^2+O(|\delta|^5),\qquad
 U=1+\gamma/q+\lambda S+O(|\delta|^3+S/q).
\]
The coefficients obtained from \eqref{eq:polys}--\eqref{eq:amp} are
\[
\begin{array}{c|rrrr}
 K&\alpha&\beta&\gamma&\lambda\\\hline
 V_4&27/2&-81/16&1/3&9/4\\
 A_4&81/4&-297/64&1/6&33/16
\end{array}
\]

Set $u=\sqrt q\,\delta$ and use $S,T$ also for the corresponding
homogeneous polynomials of $u$. Let $\nu$ be the planar Gaussian
with density $(9/(4\pi))e^{-9S/4}$. Then
\begin{equation}\label{eq:gauss}
 \frac{|b_\rho|}{\theta^n}=\frac{2c_K}{3}
 \left(1+\frac1q\E_\nu\left[\gamma+\lambda S+\beta S^2+
                       \frac{\alpha^2}{2}T^2\right]+O(q^{-2})\right).
\end{equation}
For the error bound, $e^\Phi$ is continuous on the closed simplex,
vanishes on the boundary and has unique maximum one at its center.
The amplitude is bounded by a constant times the integrable function
$P^{-1/2}$. The integral outside a small fixed disk is exponentially
small. Inside, $\Phi\le-c|\delta|^2$, so the rescaled region
$|u|>q^{1/12}$ contributes less than any inverse power of $q$.
On the remaining disk put $z=q^{-1/2}$. Taylor expansion gives
\begin{align*}
 q\Phi(zu)&=-9S/4+z\alpha T+z^2\beta S^2+z^3\Phi_5(u)+O(z^4|u|^6),\\
 U(zu,q)&=1+z^2(\gamma+\lambda S)+z^3 U_3(u)
                            +O(z^4(1+|u|^4)),
\end{align*}
where $\Phi_5,U_3$ are odd. Since $z|u|^3\le q^{-1/4}$, expansion
of the exponential through $z^3$ and multiplication leave an error
bounded by $O(z^4(1+|u|^{12})e^{-9S/4})$. Both odd terms integrate
to zero. The square of the cubic term gives the last term of
\eqref{eq:gauss}.

Under $\nu$, $S$ is exponential of rate $9/4$ and independent of
the uniform angular coordinate $\varphi$. Taking
$u_j=\sqrt{2S/3}\cos(\varphi+2\pi(j-1)/3)$ gives
$T^2=S^3\cos^2(3\varphi)/54$. Consequently
\[
 \E_\nu S=4/9,\qquad \E_\nu S^2=32/81,\qquad
 \E_\nu T^2=32/6561.
\]
The two coefficients of $1/q$ inside the parentheses are
$1/3+1-2+4/9=-2/9$ and $1/6+11/12-11/6+1=1/4$.
Substituting $q=n/4,n/12$ proves \eqref{eq:Vas} and \eqref{eq:Aas}.

For $V_4$ there is also a useful exact check. Set $t=n/8$.
The moment of $(v_1v_2v_3)^{2t}$ on the sphere is
$((2t-1)!!)^3/(6t+1)!!$ by the same Dirichlet law. Thus
\begin{equation}\label{eq:Vexact}
 \Vn=\frac{((2t-1)!!)^3}{(6t-1)!!}
     =\frac{\binom{3t}{t,t,t}}{\binom{6t}{2t,2t,2t}}.
\end{equation}
Stirling's formula gives the same $-8/(9n)$ correction.

\section{Combining the representations}\label{sec:mass}
A single representation with projective image $A_4$ has coefficient
about twice as large as one with image $V_4$. The following joint
restriction on the two families is needed for the sharp constant.

\begin{lemma}\label{lem:mass}
If $\Ap$ is nonempty, then $w_V+w_A\le1/2$.
\end{lemma}
\begin{proof}
Fix $\rho\in\Ap$ and let $\mathcal S=\Vp\cup\Ap$.
The conjugation action of $\rho$ on its endomorphisms splits as
$\mathbf1\oplus\tau$, where $\tau$ is the complexification of the
three-dimensional rotation representation of $A_4$.
It is irreducible, since the coordinate lines are distinct weight
spaces of $V_4$ and the third-turns permute them transitively.
For $\eta\in\Vp$ the traceless part of the analogous action is a sum
of three nontrivial linear characters. For $\eta\in\Ap$ it is an
irreducible $\tau_\eta$.

We claim $\rho\otimes\eta$ has no constituent in $\mathcal S$
for every $\eta\in\mathcal S$. Its character norm squared equals
$\langle\chi_{\operatorname{End}\rho},\chi_{\operatorname{End}\eta}\rangle$.
This is one unless $\eta\in\Ap$ and $\tau_\eta\simeq\tau$.
In the first case the tensor product is irreducible of dimension four.
In the exceptional case the rotation actions of $\eta$ and $\rho^*$
are equivalent. Indeed $\rho^*\simeq\rho\otimes\det(\rho)^{-1}$
in degree two, and complexification gives the same irreducible
character for the two rotation actions. There is a real orthogonal intertwiner. Indeed, a
nonzero real or imaginary part of a complex intertwiner is invertible
by irreducibility, and one may take its orthogonal factor. Changing
its overall sign if needed makes it a rotation. Lift the rotation
to $\SU(2)$. After this change of basis $\eta(g)$ differs from
$\rho^*(g)$ by a scalar for every $g$. These scalars form a linear
character, so $\rho\otimes\eta$ splits into irreducibles of degrees one and three.
This proves the claim in all cases.

Tensor the regular representation with $\rho$. It becomes two copies
of the regular representation. The original summands indexed by
$\mathcal S$, including their multiplicities, had dimension
$n(w_V+w_A)$. Their tensor products use $2n(w_V+w_A)$ dimensions
entirely outside $\mathcal S$, where only $2n(1-w_V-w_A)$ are
available. This proves the lemma.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:mass}]
Put $S_G=w_V\Vn+w_A\An$. In \eqref{eq:fourier} each term has
modulus at most $(d_\rho^2/n)|b_\rho|$. Since the weights sum to
one over all irreducibles, Lemmas~\ref{lem:high} and \ref{lem:strict}
bound the total of the remaining nonlinear terms by $O(\err)$.
Thus $D(G)\le S_G+O(\err)$. If $S_G>0$, then $C=H$ and all the
terms in $S_G$ attain their respective magnitudes at $1$, with the
same exact sign by \eqref{eq:critical}. Therefore
\[
 p_G(1)-1/h=(-1)^{n/8}S_G+O(\err),\qquad
 S_G-O(\err)\le D(G)\le S_G+O(\err).
\]
This gives \eqref{eq:mass} and \eqref{eq:sign}, completing the proof
in view of Section~\ref{sec:tetra} and Lemma~\ref{lem:mass}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:sharp}]
If $\Ap$ is empty, then $D(G)\le\Vn+O(\err)$ when $8\mid n$,
and $D(G)=O(\err)$ otherwise. If $\Ap$ is nonempty, then
$\An>\Vn$ for all sufficiently large $n$, and hence
$D(G)\le\An/2+O(\err)$. Equations \eqref{eq:Vas} and \eqref{eq:Aas}
give \eqref{eq:universal}.

For a matching family, let $\widetilde T$ be the inverse image of the
tetrahedral rotation group under $\SU(2)\to\SO(3)$. It has order
$24$. Its natural representation and its twists by the three linear
characters inflated from $A_4/V_4$ give three distinct irreducibles
of degree two, counting the trivial twist once. Indeed the half-turn
lifts have no common invariant line, and a nonidentity twist changes
the nonzero trace of a lift of a rotation of order three.
Tensoring these representations with every linear character of an
abelian group $B$ gives $3|B|$ representations of type $\Ap$ on
$\widetilde T\times B$. Their total mass is $1/2$, exhausting the
bound. This proves \eqref{eq:sharp} and both limit statements.
\end{proof}

There is a different family witnessing the joint optimality of
the base and the leading constant, even with no tetrahedral term.
For $m\ge1$ take the generalized dihedral group
\[
 B=(\Z/4\Z)^m,\qquad
 G_m=B\rtimes\langle s\rangle,\qquad
 s^2=1,\quad sbs^{-1}=-b\quad (b\in B).
\]
Here $n=2\cdot4^m$ and $G_m'=2B$. For each character $\lambda$
of $B$ of order four the matrices
\[
 b\longmapsto\operatorname{diag}(\lambda(b),\lambda(b)^{-1}),
 \qquad s\longmapsto\begin{pmatrix}0&1\\1&0\end{pmatrix}
\]
give an irreducible of type $\Vp$. The two weight lines are
interchanged, and precisely $\lambda$ and $\lambda^{-1}$ give the
same isomorphism class. These $(4^m-2^m)/2$ representations and
the $2^{m+1}$ linear characters exhaust the sum of squares.
Consequently $D(G_m)=(1-2^{-m})\Vn$ exactly. In particular
$D(G_m)/\theta^n\to2$. This family loses a term of order $n^{-1/2}$
in the normalized deviation, so it does not attain the sharp
second term of Theorem~\ref{th:sharp}.

\section{Maximizers at a prescribed order}\label{sec:extremal}
The exponential saving in Theorem~\ref{th:mass} allows one to
compare distinct representation masses even when they differ by
as little as $1/n$.

For $24\mid n$, define $\Wn$ by a twelve-letter model.
Form a uniform word containing $n/12$ copies of each element of
$A_4$. If $U$ denotes its product and $\tau_0$ the three-dimensional
rotation representation of $A_4$, put
\[
 \Wn=\tfrac13\big|\E\chi_{\tau_0}(U)\big|.
\]
For an integer $b\ge3$ define
\[
 m(b)=
 \begin{cases}
 3,& b=6,\\
 \lfloor(b-1)/2\rfloor,& b\ne6.
 \end{cases}
\]
\begin{theorem}\label{th:fixed}
For all sufficiently large $n$ divisible by eight, with $b=v_2(n)$,
\[
 \dn=
 \begin{cases}
 \tfrac12\An+\tfrac38\Wn,& 3\mid n,\\
 (1-2^{-m(b)})\Vn,&3\nmid n .
 \end{cases}
\]
If $3\mid n$, equality holds precisely for groups with $h=8$
and $\Ap\ne\varnothing$. If $3\nmid n$, equality holds precisely
for groups with $h=2^{m(b)}$ and every nonlinear irreducible of
type $\Vp$.
\end{theorem}

\subsection{Equality in the tetrahedral bound}
Assume $\Ap\ne\varnothing$, and fix $\rho\in\Ap$ with
$\End\rho=\mathbf1\oplus\tau$ as in Lemma~\ref{lem:mass}.
The character of $\tau$ takes values $3,-1,0$ on the three
possible orders $1,2,3$ in the quotient $A_4$. Thus
\[
 \End\tau\simeq\mathbf1\oplus\xi\oplus\xi^{-1}\oplus 2\tau,
\]
where $\xi$ is inflated from a nontrivial linear character of
$A_4/V_4$. Linear twisting gives precisely $n/h$ distinct twists
of $\rho$ and $n/(3h)$ of $\tau$. Indeed a linear character
stabilizes an irreducible under twisting precisely when it occurs
in its endomorphism representation.

We claim $w_A=1/2$ if and only if $h=8$ under this assumption.
If $h=8$, the twists of $\rho$ already have mass $4/h=1/2$.
Conversely, suppose $w_A=1/2$. Then $w_V=0$ and the dimension
inequality in Lemma~\ref{lem:mass} is an equality.
Tensoring by $\rho$ sends representations supported on $\Ap$
to its complement, and those supported on its complement to $\Ap$.
For the latter assertion, the whole complementary part of two
copies of the regular representation is filled by the images of
the $\Ap$-summands. The same argument applies to $\rho^*$.
It follows that $\tau\otimes\eta$ has all constituents in $\Ap$
for each $\eta\in\Ap$, since $\tau$ occurs in $\rho^*\otimes\rho$.
If $\tau_\eta\not\simeq\tau$, the displayed decomposition of
$\End\tau$ gives
$\langle\chi_{\End\tau},\chi_{\End\eta}\rangle=1$.
Then $\tau\otimes\eta$ is irreducible of degree six, a contradiction.
Hence $\tau_\eta\simeq\tau$ for every $\eta\in\Ap$, and the
intertwiner argument in Lemma~\ref{lem:mass} makes each a linear
twist of $\rho^*$, hence of $\rho$. This proves $1/2=4/h$.

For $h=8$ the linear characters and the twists of $\rho,\tau$
have masses $1/8,1/2,3/8$ and exhaust the regular representation.
Since $C=H$, twisting does not affect any $b_\rho$ or $b_\tau$.
The projection of a uniform ordering of $G$ to $A_4$ is uniform
among the words defining $\Wn$, so $|b_\tau|=\Wn$.
The image $\rho(H)$ lies in $\SU(2)$ and maps onto $V_4$.
It contains $-I$, so it is exactly the eight-element inverse image.
At $1$ and at the element of $H$ mapping to $-I$, the degree-two
terms have opposite signs and full magnitude. The degree-three
terms are identical there and attain their full magnitude, since
both elements act trivially under $\tau$. All these coefficients
are real. Choosing between the two elements therefore gives exactly
\[
 D(G)=\tfrac12\An+\tfrac38\Wn.
\]
Here $\Wn=O(n^2 3^{-n/2})$ by Lemma~\ref{lem:high} applied to the
group $\widetilde T\times B$ of the required order.

If $0<w_A<1/2$ then $1/2-w_A\ge 1/n$ and
\[
 D(G)\le\tfrac12\An-(1/2-w_A)(\An-\Vn)+O(\err)<\tfrac12\An
\]
for large $n$. If $w_A=0$, then $D(G)\le\Vn+O(\err)<\An/2$
by the opposite signs of the first corrections in
\eqref{eq:Vas}--\eqref{eq:Aas}. This proves the first case of
Theorem~\ref{th:fixed}.

The equality criterion includes groups beyond the direct products
of Theorem~\ref{th:sharp}. For $j\ge2$ take the subgroup of
$\widetilde T\times\cyc_{3^j}$ consisting of pairs with the same image
under the quotient maps to $\cyc_3$. Its order is $8\cdot3^j$.
It surjects onto $\widetilde T$, so it has a representation of
tetrahedral type. Its derived subgroup lies in $Q_8\times\{1\}$ and
surjects onto $Q_8=\widetilde T'$, hence has order eight.
Its abelianization is cyclic of order $3^j$, unlike that of
$\widetilde T\times B$ for abelian $B$ of order $3^{j-1}$.

\subsection{The Klein four-group mass}
We first describe $w_V$ for any $G$. Set
$U=G/(G^2 H)$, where $G^2$ is generated by squares, and
let $r=\dim_{\F_2}U$. For each $G$-invariant homomorphism
$\lambda:H\to\{\pm1\}$ define an alternating form by
\begin{equation}\label{eq:alt}
 (-1)^{\beta_\lambda(\bar x,\bar y)}=\lambda([x,y]).
\end{equation}
Here $[x,y]=xyx^{-1}y^{-1}$ and the bars denote images in $U$.
Indeed $H/\ker\lambda$ is central of exponent at most two in
$G/\ker\lambda$, so commutation there is bilinear and kills squares.
The map $\lambda\mapsto\beta_\lambda$ is linear and injective,
since commutators generate $H$.

\begin{lemma}\label{lem:klein}
One has
\[
 w_V=\frac{\#\{\lambda:\operatorname{rank}\beta_\lambda=2\}}h .
\]
\end{lemma}
\begin{proof}
In a representation of type $\Vp$, $H$ acts by scalars $\pm I$
because the projective image is abelian and commutators have
determinant one. The scalar character is $G$-invariant.
For any invariant $\lambda$ as in \eqref{eq:alt}, the
$\lambda$-isotypic space of the regular representation restricted
to $H$ has dimension $n/h$. Its $G$-irreducibles are precisely
those on which $H$ acts by $\lambda$, with regular multiplicities.

For any such irreducible $\eta$, the inverse image $R$ of
$\operatorname{rad}\beta_\lambda$ in $G$ consists exactly of the
elements acting by scalars. This follows by commutation and
Schur's lemma. Outside $R$ the trace is zero, since some conjugation
changes the matrix to its negative. Character orthogonality gives
$(\dim\eta)^2=[G:R]=2^{\operatorname{rank}\beta_\lambda}$.
Its projective image is $G/R$, so precisely rank two gives
type $\Vp$. Summing dimensions proves the lemma.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{th:fixed}]
Assume $8\mid n$ and $3\nmid n$. There is no tetrahedral term.
We will show $w_V\le1-2^{-m(b)}$ and characterize equality.

All the characters in Lemma~\ref{lem:klein} factor through
$H/(H^2[G,H])$. Unless $H$ is central and elementary abelian
of exponent at most two, the order of this quotient is at most
$h/2$. The trivial character gives rank zero, so in that case
$w_V<1/2$. We may also discard $H=1$.

Now let $H$ be central elementary abelian of order $2^s$, $s\ge1$.
The forms in \eqref{eq:alt} constitute an $s$-dimensional space
of alternating forms on $U$, and $r+s\le b$. Suppose one form has
rank at least four. Restrict to a four-dimensional subspace where
it is nonsingular. The Pfaffian of the restriction,
$a_{12}a_{34}+a_{13}a_{24}+a_{14}a_{23}$ in characteristic two,
is then a nonzero function of the $s$ parameters of degree at most two.
It is nonzero on at least a quarter of all inputs. To see this,
multilinearize and fix all variables outside a monomial of maximum
degree. The surviving polynomial has that monomial with coefficient
one and so takes the value one at least once.
Consequently $w_V\le3/4-2^{-s}$, the extra loss accounting for
the zero form. Here $r\ge4$, so $b\ge5$ and $m(b)\ge2$.

Otherwise every nonzero form has rank two. These forms are
decomposable bivectors in $\bigwedge^2 U^*$, whence
$s\le\max(r-1,3)$ by \cite[Corollary 7]{gpp} when $r\ge3$.
For clarity, the two-dimensional supporting subspaces of any
two of the forms meet in a line, since disjoint supports would
give rank four for their sum. Fix two such planes. Each further
plane either contains their common line or lies in their
three-dimensional span. A plane containing the line but extending
outside that span cannot meet a plane in the span avoiding the
line. Thus all planes share a line or all are in that span.
The spaces of forms in these cases have dimensions at most $r-1$
and three respectively. The one-dimensional case is immediate.
When $r=2$ one has $s\le1$. Together with $r+s\le b$ this gives
$s\le m(b)$. Indeed for $s\ge4$ one has $2s+1\le b$,
while $s=3$ requires $b\ge6$ and $s=2$ requires $b\ge5$.

It follows that $w_V\le1-2^{-m(b)}$.
Equality requires $s=m(b)$ and all nonzero forms of rank two.
Then linear characters and the representations of type $\Vp$
exhaust the regular representation by Lemma~\ref{lem:klein}.
Conversely, the criterion stated in the theorem gives that mass
and $D(G)=w_V\Vn$ exactly, using \eqref{eq:fourier} at $1$.
Any smaller mass is smaller by at least $1/n$, because $2^{m(b)}$
divides $n$. This loss exceeds the remainder in \eqref{eq:mass}
for all sufficiently large $n$.

For $b\ne6$ use $G_{m(b)}$ from Section~\ref{sec:mass} times an
abelian group of order $n/2^{2m(b)+1}$. A direct product with an
abelian group preserves the required representation types and the
order of the commutator subgroup. For $b=6$ put $E=\F_2^3$ with
basis $e_1,e_2,e_3$. On $E\times\bigwedge^2 E$ take the product
\[
 (x,u)(y,v)=
 \left(x+y,\ u+v+\sum_{i<j}x_i y_j e_i\wedge e_j\right).
\]
The extra summand is bilinear, giving associativity, identity
$(0,0)$ and inverses by solving in the central coordinate.
The commutator is $(0,x\wedge y)$, so the derived subgroup is
central of order eight. Every nonzero alternating form on $E$
has rank two. This realizes the bound at order $64$, and an
abelian direct factor gives the remaining orders in this case.
\end{proof}

\subsection{An elementary check at central index four}
There is a separate way to see the small examples and the sign of the Klein four-group term. Suppose $[G:Z(G)]=4$ and put $\ell=|Z(G)|$.
Then $G/Z(G)$ is a Klein four-group, since a cyclic central quotient
would give an abelian group. Choose lifts $a,b$ of two generators.
Their commutator $c$ is central, nontrivial, and of order two
since $a^2$ is central. Thus $H=\{1,c\}$ and $\ell$ is even.
Exchanging adjacent elements from different noncentral cosets multiplies
the product by $c$. In the order grouped by cosets with representatives
$1,a,b,ab$, the central contribution is
$(\prod_{z\in Z(G)}z)^4=1$. The other factors give
$a^\ell b^\ell(ab)^\ell=c^{\ell/2}$ since $a^{2\ell}=b^{2\ell}=1$.

Discard the central letters and retain the word of the other three
coset types. It is uniform among words with $\ell$ copies of each.
Pair consecutive letters and exchange the first unequal pair if one
exists. This involution cancels the signed imbalance except when the two letters in every pair agree. The surviving words have even inversion number,
and compressing each pair to one letter counts them exactly.
It follows that
\[
 p_G(1)-p_G(c)=(-1)^{\ell/2}\,
 \frac{\binom{3\ell/2}{\ell/2,\ell/2,\ell/2}}{\binom{3\ell}{\ell,\ell,\ell}} .
\]
This signed count is the standard evaluation of the multiset
inversion enumerator at $-1$ \cite[\S26.16]{dlmf}, obtainable by
applying \cite[Theorem~2.1]{sw} twice.
Since $Y$ is supported on $\{1,c\}$, $D(G)$ equals \emph{half} the
absolute difference of these probabilities. In particular at $\ell=2$ one
gets $7/15$ and $8/15$. The exponent in Theorem~\ref{th:sharp} is
already visible here, whereas the normalized deviation tends to one.

\subsection{A finite obstruction to the bound without a correction}
The formula for a group with $\Ap\ne\varnothing$ and $h=8$ in
Section~\ref{sec:extremal} is exact at every such order.
For example take $G=\widetilde T\times\cyc_3$, of order $72$.
Then
\[
 3^{27}D(G)\ \ge\ 3^{27}\An/2
  =\frac{548532847507876082820621}{273672889838616265627630}
  >2 .
\]
For a reproducible evaluation take $q=6$ in \eqref{eq:critical},
and put $M=(1-p)^2+4s$ and $J=4(1-p)+8s$ in the simplex notation
of Section~\ref{sec:tetra}. The middle quantity is exactly
\[
 \frac{3^{27}}{2\cdot16^6}\,
   \E\!\left[s^3 M^5(67M-6J)\right].
\]
Expand the polynomial and replace each monomial
$x_1^i x_2^j x_3^k$ by
$(2i-1)!!(2j-1)!!(2k-1)!!/(2i+2j+2k+1)!!$,
with $(-1)!!=1$. The computation supplies a finite example and is
not used in the asymptotic proof.

\subsection*{Guide to the effective bounds}
Appendix A combines the estimates and gives the exact maximum at each order
divisible by eight. Appendices B and C bound the remaining representations.
Appendix D controls the tail of the tetrahedral integral. Appendix E
evaluates the finite cases. Appendix F treats orders prime to three,
including the exception at order sixteen. The asymptotic argument in
Appendix G can be read directly after Section~\ref{sec:extremal}.
Within each appendix, numbers in parentheses refer to local displays unless otherwise specified.
\appendix
\clearpage
\hypertarget{part0}{}\section{Global comparison and equality cases}\label{part0}

The proof uses the trace identities of Section 2, the coefficients of Section 4 and the equality arguments of Section 6. All finite bounds below are rational comparisons, with each displayed terminating decimal interpreted exactly.

\subsection*{Theorem}

Let \(G\) be finite, \(n=|G|\), \(H=G'\), \(h=|H|\), \(\pi:G\to G/H\). Let \(Y\) be the product of all elements of \(G\), once each in uniform random order. Set
\[
 C=\pi^{-1}\Big(\prod_{g\in G}\pi(g)\Big),\qquad
 D(G)=\max_{y\in C}\left|\Pr(Y=y)-1/h\right|,\quad
 \theta=3^{-3/8},\quad D_{\max}(n)=\max_{|G|=n}D(G).
\]
Then the least constant in \(D(G)\le C_*\theta^n\) for all finite groups is
\[
 \boxed{C_*=3^{54}\big(A(144)/2+3W(144)/8\big)}
 =2.021945429144712673572310859443127066701\ldots.
\]
Its reduced fraction is given by the following numerator and denominator, also in exact output (\texttt{compare.txt}).

\par\begingroup\small\ttfamily
812216820601402379179596375396048948682547764087661273385630024912430630947\par
401700663575758256618001438687256165511749071307152544535602542147013225000\par
\par\endgroup

Equality holds precisely at order 144 with \(h=8\) and a degree-two irreducible of projective image \(A_4\). There are exactly \textbf{four} such groups up to isomorphism, described in Appendix A.5. In each, the unique point of maximum absolute error is the identity.

More generally, the following formulas are exact at \textbf{every} order divisible by eight. We use \(V,A,W\) from \S{}\S{}4 and 6. Let \(b=v_2(n)\) and \(m=\lfloor(b-1)/2\rfloor\) except \(m=3\) for \(b=6\).
\[
 D_{\max}(n)=
 \begin{cases}
 A(n)/2+3W(n)/8 & 24\mid n,\\
 47/36036 & n=16,\\
 (1-2^{-m})V(n)&8\mid n,\ 3\nmid n,\ n\ne16.
 \end{cases}
\]
For the first line the criterion is \(h=8\) and existence of a tetrahedral type. For the second it is \(h=4\). For the third it is \(h=2^m\) and every nonlinear irreducible has degree two with projective image \(V_4\). The two latter cases, including the change at 16, are proved in the \hyperlink{part5}{fixed-order proof}. The global maximum only needs the first case and a uniform exclusion of the other orders.

\subsection*{1. A uniform reduction to the tetrahedral type}

For an irreducible unitary representation \(\rho\) put \(d=d_\rho\), \(b_\rho=\mathbb E\chi_\rho(Y)/d\), and \(L_\rho=\theta^{-n}|b_\rho|\). Conjugation preserves the law. Character inversion, with the linear characters giving \(\mathbf1_C/h\), gives
\[
 \theta^{-n}D(G)\le\sum_{\rho:\ d_\rho\ge2}(d_\rho^2/n)L_\rho.
 \tag{1}
\]
Including linear characters, the weights sum to one. Write \(w_V,w_A\) for the weights of the two degree-two types with projective image \(V_4,A_4\), and \(w_2\) for the weight of all degree-two representations. Set
\[
 T(n)=V(n)/\theta^n,\qquad a(n)=A(n)/(2\theta^n),\qquad w(n)=W(n)/\theta^n.
\]
By \S{}4 , the \(V_4\) type requires \(8\mid n\) and has \(L_\rho=T(n)\). The \(A_4\) type requires \(24\mid n\) and has \(L_\rho=2a(n)\). A missing type contributes zero. For \(t=n/8\) we have
\[
 T(n)=3^{3t}\frac{((2t-1)!!)^3}{(6t-1)!!}.
\]
It increases strictly to 2 by its consecutive ratio and Stirling's formula. Thus \(T(n)<2\).

Here are the other bounds, with their proofs linked.

\par\textcolor{teal}{\textbullet}\quad For all the \hyperlink{part1}{other degree-two types}, \(L_\rho\le3^{9/2}/70<2.005\), and \(L_\rho\le1.687(9/10)^{(n-24)/12}\) at \(n\ge24\).
\par\textcolor{teal}{\textbullet}\quad The \hyperlink{part2}{higher-degree bound} handles all \(d\ge4\), with \(L_\rho<2\) except possibly \(n=20,d=4\). There the entire nonlinear contribution is below 1.79 if that degree occurs.
\par\textcolor{teal}{\textbullet}\quad For \(d=3,\ n<36\) use the \hyperlink{part4}{small-order argument and circuit counts}. For \(n\ge39\) use (3) of the higher-degree bound, giving \(L_\rho<1.7\). The only intervening order admitting degree three is 36. Here at least two linear characters occur and the total scaled error is at most \((27\cdot2.118+7\cdot2)/36<2\), as proved in that bound.
\par\textcolor{teal}{\textbullet}\quad At \(n=24\), the sharper individual estimates for \(d\ge3\) are \(L_\rho<1\) for \(d=3\) and \(<1.186\) for \(d=4\). At \(n=48\) use \(L_\rho<0.75\) for all \(d\ge3\). For all \(d\ge3,\ n\ge72\),
\[
 L_\rho\le U(n)=0.46\binom{n+1}{2}3^{-n/8}<\frac{9}{2n}.
 \tag{2}
\]
The function \(U(n)\) decreases there, and \(U(168)<10^{-6}\).

Consequently every group with \(w_A=0\) satisfies \(\theta^{-n}D(G)<2.005\). This includes all \(24\nmid n\). We next prove the exact fixed-order result even when the maximum itself is below 2.

\subsection*{2. Two-sided effective control of the tetrahedral integral}

For \(24\mid n,\ 24\le n\le960\) the \hyperlink{part4}{Dirichlet recurrence and independent verification} yield the following finite comparisons.
\[
\begin{array}{c|c}
 n & \text{bound on }a(n)\\\hline
 24 &1.816<a(n)<1.817\\
 48 &1.965<a(n)<1.966\\
 72\le n\le960,\ n\ne144 &2<a(n)<2.02155\\
 144 &2.02194<a(n)<2.02195
\end{array}
\]
For \(n\ge984\), put \(q=n/12\), \(Q=q-1\). The \hyperlink{part3}{upper tail estimate} gives
\[
 a(n)\le 2\left(1+\frac1{3Q}+\frac{30}{Q^2}
                   +\frac{9q}{2}(19/25)^Q\right)<2.018.
\]
We also need an effective lower bound at these orders. Use the same coordinates \(t,z\) and write \(H_0=a(n)/2\). On \(t\le1/2\) the integrand \(P^{Q/2}D_*^Q R\) in that note is convex in \(z\), since the three factors are nonnegative, increasing and convex there. The angular mean is at least its value at zero. At zero \(D_*\ge1\) and \(R\ge1-t^2/8\), so with \(s=t^2\)
\[
 H_0\ge\frac{3q}{2}\int_0^{1/4}(1-3s)^{Q/2}(1-s/8)\,ds
 \ge\frac q{q+1}\left(1-\frac{1}{12(q+3)}-2^{-(q+1)}\right).
\]
For the second inequality integrate up to \(1/3\) and subtract the discarded part with \(1-s/8\le1\). It follows that
\[
 a(n)>2-3/q=2-36/n\qquad(q\ge82).
 \tag{3}
\]

\subsection*{3. Exact maximum at multiples of 24}

\textbf{With a tetrahedral representation.} The \hyperlink{part2}{tensor argument} strengthens the estimate in Section 5 to \(w_2\le1/2\) whenever \(w_A>0\). Indeed tensoring with a fixed tetrahedral irreducible sends every degree-two irreducible either to an irreducible of degree four or to constituents of degrees one and three. Thus all degree-two summands in the regular representation land in the complementary part of two regular representations.

The algebraic equality argument of \S{}6.1  gives \(w_A=1/2\) precisely when \(h=8\) under \(w_A>0\). It has no size hypothesis. In this case the linear, tetrahedral and rotation constituents have total weights \(1/8,1/2,3/8\) respectively. The two points of \(H\) mapping to \(I\) and \(-I\) under the chosen degree-two representation have opposite full degree-two terms and identical full degree-three terms. All coefficients are real. Choosing between them gives exactly
\[
 \theta^{-n}D(G)=a(n)+3w(n)/8. \tag{4}
\]
This value is realized at each such order by the binary tetrahedral group times any abelian group of order \(n/24\).

If \(0<w_A<1/2\) and \(n\ge72\), then \(1/2-w_A\ge4/n\), and all other degree-two terms have \(L_\rho\le2\). By (1)--(3),
\[
 \theta^{-n}D(G)
 \le a(n)-(1/2-w_A)(2a(n)-2)+9/(2n)<a(n).
\]
Here \(a(n)>1.8\) suffices. At \(n=24\), \(w_A\) is a multiple of \(4/24\), but in fact \(h=8\) necessarily. The map to \(A_4\) gives a quotient of the abelianization of order three, and \(H\) maps onto \(Q_8\) under \(\rho\). At \(n=48\), the same facts imply \(h=8\) or 16. If \(h=16\), every tetrahedral twist orbit has \(n/h=3\) members, since its endomorphism representation has no nontrivial linear constituent. Hence \(w_A=1/4\). In (1), giving the other degree-two terms weight up to \(1/4\) and the remaining mass the bound \(0.75\) gives at most \(a(48)/2+1/2+3/8<a(48)\). More explicitly the upper bound increases with \(w_2\) up to \(1/2\).

\textbf{Without a tetrahedral representation.} For \(72\le n\le960\), (1) gives at most 2, strictly below \(a(n)\). At 24 and 48 the Klein mass satisfies \(w_V\le1/2\) by the rank-two mass argument in \S{}6.2. That argument uses only \(b=v_2(n)\) in bounding \(w_V\), irrespective of the odd divisor. All remaining nonlinear terms are below 1.687. Thus (1) is bounded by \((T(n)+1.687)/2\), below \(a(n)\) using \(T(24)<1.94\) and \(T(48)<2\).

Finally let \(n\ge984\). The same unconditional rank-two argument gives \(w_V\le1-2^{-m}\), with \(2^m\le\sqrt n\) including \(b=6\). All other nonlinear terms have \(L_\rho<1/2\) by the exponential envelopes. Therefore
\[
 \theta^{-n}D(G)\le 2-\frac{3}{2\sqrt n}<2-\frac{36}n<a(n).
\]
The strict middle comparison holds for \(n>576\). This completes the proof of (4) as the exact maximum at every positive multiple of 24 and establishes the equality criterion.

\subsection*{4. Global comparison}

By Appendix A.1 the only orders requiring comparison are multiples of 24. The \hyperlink{part4}{trace calculation} gives the following values of (4), truncated downward at twelve decimal places. Comparisons use the full fractions.

\begin{center}\begin{tabular}{cc}\toprule
\(n\) & \(\theta^{-n}D_{\max}(n)\)\\
\midrule
24 & 1.840129426080\\
48 & 1.965332335116\\
72 & 2.004338042210\\
96 & 2.016994745480\\
120 & 2.021072284435\\
144 & 2.021945429144\\
168 & 2.021546198202\\
192 & 2.020648614646\\
\bottomrule\end{tabular}\end{center}

For every multiple of 24 with \(n\ge168\), \(w(n)\le U(n)<10^{-6}\) by applying (2) to a realizing group. Thus every such order has scaled maximum below \(2.02155+(3/8)10^{-6}<2.02194\). In particular this argument only requires evaluating \(W\) through 144. The exact values at 168 and 192 are redundant checks. The unique maximizing order is 144. More precisely, for \textbf{all} orders \(n\ne144\) the normalized error is strictly less than \(2.021551\). The finite arithmetic and exact fraction for the winner are in \texttt{compare.py} and \texttt{compare.txt}.

\subsection*{5. Exactly four maximizing groups}

Let \(P=C_9\) or \(C_3\times C_3\) act on \(Q_8=\{\pm1,\pm i,\pm j,\pm k\}\) through a surjection onto \(C_3\), cyclically permuting \(i,j,k\). Start with \(Q_8\rtimes P\) and adjoin a central element \(u\) with
\[
 u^2=1\quad\text{or}\quad u^2=-1\in Q_8.
\]
In the first case take a direct factor \(C_2\); in the second take the quotient of \((Q_8\rtimes P)\times C_4\) identifying the involution of \(C_4\) with \(-1\). Both choices have order 144 and derived subgroup \(Q_8\), since the third-turn acts without fixed vectors on \(Q_8/\{\pm1\}\) and \(Q_8'=\{\pm1\}\). Pull the natural binary tetrahedral representation back to \(Q_8\rtimes P\) and send \(u\) to \(I\) or \(iI\), respectively. This gives the required tetrahedral type.

Conversely, in an equality group \(H\) maps isomorphically onto \(Q_8\). The projective map \(\alpha:G\to A_4\) sends \(H\) onto \(V_4\). A Sylow 3-subgroup \(P\) maps injectively to \(G/H\), is abelian of order nine, and acts on \(H\) via an order-three group of automorphisms. Indeed this action is conjugation through \(\alpha\) on the faithful image of \(H\), and \(\alpha(P)\) has order three. Up to choices of generators this is the action above. All surjections \(P\to C_3\) are equivalent under automorphisms of \(P\), and an order-three automorphism of \(Q_8\) cycles the three pairs of imaginary units, whose signs can be chosen compatibly.

The abelian group \(G/H\) of order 18 has a unique involution. Its lift has projective image in \(V_4\), so multiplication by a member of \(H\) gives a lift \(u\) with \(\alpha(u)=1\). It centralizes \(H\) since \(H\) is represented faithfully. All \([u,p]\), \(p\in P\), belong to \(H\cap\ker\alpha=\{\pm1\}\), central since the nonidentity element is characteristic in \(H\). Therefore \(p\mapsto[u,p]\) is a homomorphism to \(C_2\) and is trivial. Now \(G=\langle H,P,u\rangle\) and \(u^2\in\{\pm1\}\). The presentations already constructed surject onto \(G\) and have its order. The Sylow 3-subgroup of the abelianization distinguishes \(P\), and the Sylow 2-subgroup of the center is \(C_2^2\) or \(C_4\), distinguishing the other choice. To see the latter directly, the center in \(H\) is exactly \(\{\pm1\}\), and the 2-part of \(G/H\) has order two, already covered by \(u\).

Finally, \(n/8=18\) is even and the signed trace (\texttt{circuits.txt}) of the rotation term at 144 is positive. Thus the two nonzero types have matching signs at \(1\). At \(-1\) exactly one changes sign. The other six elements of \(H\) have zero trace in the two-dimensional type. This proves the claimed uniqueness of the maximizing point.
\clearpage
\hypertarget{part1}{}\section{Degree two outside the exceptional types}\label{part1}

This appendix uses the notation of Sections 1--6. Put \(\theta=3^{-3/8}\), \(q=n/|K|\) for the projective image \(K\) of a degree-two irreducible \(\rho\), and \(R_\rho=\theta^{-n}|b_\rho|\). The bounds are for individual normalized trace coefficients. The corresponding weight in the pointwise error bound is \(4/n\) per representation.

\textbf{Claim.} For \(K\not\simeq V_4,A_4\),
\[
 R_\rho\le 3^{9/2}/70<2.005.
\]
Equality in the first inequality occurs precisely for \(K\simeq S_3,\ n=12\), for instance on inflating the two-dimensional representation of \(S_3\) to \(S_3\times C_2\). For \(n\ge24\) there is the stronger bound
\[
 R_\rho\le 1.687\,(9/10)^{(n-24)/12}.
\]
All decimals in inequalities denote exact rationals. The proof below also gives stronger separate bounds at many orders.

By the classification of finite rotation groups, the remaining possibilities are the dihedral groups of order \(2m,\ m\ge3\), the octahedral group and the icosahedral group. Cyclic image would force reducibility. See \href{https://math.mit.edu/~etingof/groups.pdf\#page=22}{Etingof, Groups Around Us, Theorem 10.2 and the rotation counts on p. 4}. Each projective matrix appears exactly \(q\) times, up to scalars. In the formula of Section 2 for \(b_\rho\) in degree two, replacing the matrices by chosen unitary representatives only changes the answer by a common unit scalar, since each matrix enters every summand exactly once.

\subsection*{1. Dihedral images}

With \(\zeta=e^{2\pi i/m}\), use the representatives
\[
 \begin{pmatrix}1&0\\0&\zeta^j\end{pmatrix},
 \qquad
 \begin{pmatrix}0&1\\\zeta^j&0\end{pmatrix}
 \qquad(0\le j<m).
\]
These generate the standard dihedral group projectively, with the diagonal generator rotating the sphere about its polar axis and the coordinate interchange a horizontal half-turn. A uniform vector on the complex unit sphere up to phase can be written \((\sqrt u,e^{i\phi}\sqrt{1-u})\), where \(u\) is uniform on \([0,1]\) and \(\phi\) is independently uniform modulo \(2\pi\). Write
\[
 r=u(1-u),\qquad t=u^m-(-1)^m(1-u)^m.
\]
The product of one copy of each diagonal matrix element is \(t\), and the product from the second class of representatives is \(r^{m/2}(e^{im\phi}-(-1)^m e^{-im\phi})\). The second class has trace zero. Hence the angular integral gives zero for odd \(q\), and gives a factor of modulus \(\binom q{q/2}\) for even \(q\).

Suppose from now on that \(q\) is even, and write \(p=mq/2=n/4\). The sum of trace-to-matrix-element ratios over the \(m\) diagonal representatives equals
\[
 \frac{m\big(u^{m-1}-(-1)^m(1-u)^{m-1}\big)}{t}
 =2m+(1-2u)t'/t.
\]
The first form follows by differentiating the homogeneous product \(\prod_j(x+\zeta^jy)\) in direction \((1,1)\) at \((u,1-u)\). The ratio is used only after multiplication by \(t^q\), which removes any singularity. Thus the radial integral in the trace formula is
\[
 \int_0^1 r^p\left[(2p+1)t^q-\tfrac12(1-2u)(t^q)'\right]du
 =\frac p2\int_0^1r^{p-1}t^q\,du.
\]
Here integration by parts has zero endpoint term and uses \(4r+(1-2u)^2=1\). In particular
\[
 \boxed{\displaystyle
 R_\rho=3^{3p/2}\frac p2\binom q{q/2}
             \int_0^1r^{p-1}t^q\,du.}
\]
One can evaluate this identity exactly by summing
\[
 \int_0^1r^{p-1}t^q\,du
 =\sum_{j=0}^q(-1)^{(m+1)j}\binom qj
 \frac{(p+mj-1)!\,(p+m(q-j)-1)!}{(4p-1)!}.
\]

For \(m=3\), \(t=1-3r\). The cases \(q=2,4\) have \(|b_\rho|=1/70,277/3233230\) respectively. The second case gives \(R_\rho<1.687\). Increasing \(q\) by two multiplies the scaled bound by at most
\[
 4\frac{q+1}{q}\,3^{9/2}
    \max_{0\le r\le 1/4}r^3(1-3r)^2
 =4\frac{q+1}{q}\,3^{9/2}\frac4{3125}<9/10
 \quad(q\ge4),
\]
where the maximum is at \(r=1/5\).

For \(m\ge4\), monotonicity of the finite-dimensional \(\ell^m\) norm gives
\[
 |t|^q\le (u^4+(1-u)^4)^{p/2}.
\]
Set \(X=3^{3/2}r(1-4r+2r^2)^{1/2}\). The maximum of \(X^2=27r^2(1-4r+2r^2)\) on \(0\le r\le1/4\) is at \((3-\sqrt5)/4\) and is less than \((14/25)^2\). Consequently
\[
 R_\rho\le \frac p2\binom q{q/2}\int_0^1 X^p\,\frac{du}{r}
 \le \frac{5913}{5005}\frac p4(4/5)^{p-4}.
\]
Indeed, \(4\int X^4 du/r=4\cdot3^6(2\cdot3!\,11!+2(7!)^2)/15!=5913/5005\). The binomial ratio \(\binom q{q/2}/2\le 2^{q-2}\le 2^{(p-4)/2}\) follows by increasing \(q\) by two at a time and using \(q\le p/2\). Finally \((14/25)\sqrt2<4/5\). This bound is nonincreasing for integers \(p\ge4\), and from \(p=6\) onwards each unit increment has ratio at most \(14/15<(9/10)^{1/3}\), proving the stated envelope.

\subsection*{2. Octahedral and icosahedral images}

Let \(N=|K|\) be \(24\) or \(60\), respectively. Both groups contain a Klein four-group. The anticommuting lifts of two perpendicular half-turns show that \(-I\in\rho(G)\) and hence \(q\) is even, as in \S{}4.1. For unit \(v\in S^2\), write \(P(v)\) for the product of the moduli of one overlap for each rotation of \(K\). A lift of a rotation through angle \(2t\) around unit axis \(a\) has overlap \(\cos t+i\sin t(a\cdot v)\). A half-turn has trace zero. For each nonidentity inverse pair other than half-turns the sum of half-trace-to-overlap ratios is
\[
 \frac{2\cos^2t}{\cos^2t+\sin^2t(a\cdot v)^2}\ \in[0,2].
\]
Including identity and multiplicities, the correction subtracted from \(n+1\) is between 0 and \(n\). The bound extends across zeros of half-turn overlaps by continuity. Therefore
\[
 R_\rho\le (n+1)\,\mathbb E_{S^2}\left[(\theta^{-N}P(v))^q\right].
\]

Let \(H(v)\) be the product of the dot products with one unit vector for each half-turn axis, with arbitrary orientations. Its degree \(J\) is \(9\) or \(15\). The axes for each fixed rotation angle have average squared projection \(1/3\), because their second moment matrix commutes with \(K\) and the rotation action is irreducible over \(\mathbb R\). A preserved line would make the rotations about it a cyclic subgroup of index at most two, which neither group has. AM--GM on inverse pairs at each angle yields
\[
 \theta^{-N}P(v)\le L|H(v)|,\qquad
 L=\begin{cases}
  3^9(1/2)^4(2/3)^3,& S_4,\\
  3^{45/2}(1/2)^{10}(11/36)^6,& A_5.
 \end{cases}
\]
Here the order-three angle contributes \(1/2\) per pair, the order-four angle contributes \(2/3\), and the product of the two mean factors for the order-five angles \(2\pi/5,4\pi/5\) is \(11/36\).

For completeness, the following computation uses the \href{https://arxiv.org/pdf/0903.5084\#page=3}{Macdonald--Mehta integral, Etingof, Theorem 3.1(i), with the conventions of \S{}2.1}. The reflections with the specified unit normals are negatives of the half-turns and generate \(W=\{\pm g:g\in K\}\). Indeed the product of the three reflections associated to a Klein four-group is \(-I\), and the half-turns generate \(K\) (transpositions generate \(S_4\), and the involutions generate a nontrivial normal subgroup of the simple group \(A_5\)). Conversely each reflection of \(W\) is of this form. There are three fundamental degrees \(d_1,d_2,d_3\), with values
\[
 (2,4,6)\quad\text{or}\quad(2,6,10)
\]
respectively. To recover these numbers, one has \(d_1=2\) by the invariant norm and absence of linear invariants, \(\prod_i d_i=2N\) by \S{}2.1 of the cited paper, and \(\sum_i(d_i-1)=J\) by Theorem 3.1(ii) and Proposition 4.7 there.

The positive roots in the cited normalization have norm \(\sqrt2\). Separating a three-dimensional standard Gaussian into its independent radius and direction gives, for each positive integer \(k\),
\[
 \mathbb E_{S^2}H^{2k}
 =\frac{\prod_i (k d_i)!}{(k!)^3\,2^{Jk}(2Jk+1)!!}.
\]
For \(k=1\) this gives \(1/9699690\) and \(1/1203362940780\) respectively. Taking \(k\)-th roots and using Stirling and continuity on the compact sphere gives
\[
 \|H\|_\infty^2=\frac{\prod_i d_i^{d_i}}{(4J)^J}.
\]
In the two cases \(L^2\|H\|_\infty^2\) is \(1/16\) and \(1667889514952984961/225179981368524800000<1/125\). Also \((2N+1)L^2\mathbb E H^2<0.672,0.188\) respectively. Bounding \(q-2\) of the factors by the supremum and using \((N(q+2)+1)/(Nq+1)<2\) proves
\[
 R_\rho<
 \begin{cases}
  0.672(1/8)^{q/2-1},& S_4,\\
  0.188(2/125)^{q/2-1},& A_5.
 \end{cases}
\]
These imply the common envelope by comparison at \(q=2\) and at each increment by two. This ends the proof.

The individual \(S_3\) maximum at order 12 does not give a value of the global pointwise discrepancy on its own. For example on \(S_3\times C_2\) the two degree-two constituents have total mass \(2/3\), and since they are linear twists on a group with \(C=G'\) in this example they add at the identity to give \(\theta^{-12} D=3^{9/2}/105\). Here \(C=G'\) follows from the abelianization \(C_2\times C_2\).
\clearpage
\hypertarget{part2}{}\section{Explicit control of higher degrees}\label{part2}
\begingroup\fontsize{10.5}{12.8}\selectfont

These arguments continue the trace method of \S{}2. All estimates are for the original model. Let \(n=|G|\), let \(\rho\) be an irreducible unitary representation of degree \(d\ge3\), and write
\[
 b_\rho=d^{-1}\mathbb E\chi_\rho(Y),\qquad
 L_\rho=3^{3n/8}|b_\rho|,\qquad r=d-1.
\]
The prefactor \(d^2/n\) must still be applied when summing these bounds on absolute Fourier contributions to \(3^{3n/8}D(G)\).

\subsection*{A finite bound with scalar letters removed}

Remove any \(f\) of the group elements acting as scalar matrices, possibly none, and put \(m=n-f\). Their contribution has absolute value one. Deleting the chosen letters from the uniform order leaves a uniform order of the remaining \(m\) distinct letters. In particular \(f=1\) is always possible. Schur orthogonality gives \(d^2 f\le n\) using the character norm. Thus \(m>r\).

Use falling factorials \((a)_j=a(a-1)\cdots(a-j+1)\), and set
\[
 c_j=(1-j/d)\frac{(m)_j}{(m+r)_j}\quad(0\le j\le d),\qquad
 F=\sum_{j=0}^{r}(c_j-c_{j+1})^2+\sum_{j=2}^{r}(j-1)c_j^2.
\]
We claim \(L_\rho\le B_d(n,f)\), where
\[
 B_d(n,f)=\binom{m+r}{r}
 \left(\frac{3^{3/8}}{\sqrt d}\right)^n
 \left[d^f \left(\frac{n-fd}{m}\right)^{m-r}
 \frac{n^r}{(m)_r}F\right]^{1/2}. \tag{1}
\]

\textbf{Proof.} For each unit vector \(u\) in the complex sphere choose coordinates with first basis vector \(u\). For an indeterminate matrix \(X\) in this basis write \(a=X_{11}\), and let \(e_j(X)\) be the sum of principal minors of size \(j\). Put
\[
 P(X)=\sum_{j=0}^r (-1)^j c_j a^{r-j}e_j(X).
\]
Set \(X=\sum_g z_g\rho(g)\) with the sum over the remaining letters. The trace and sphere identities in \S{}2, applied at length \(m\), express \(b_\rho\) up to a scalar of absolute value one as
\[
 \binom{m+r}{r}\frac1{m!}
 [\prod_g z_g]\int a^{m-r}P(X)\,d\mu(u).
\]
The ratio \(\binom{m-j+r}{r}/\binom{m+r}{r}\) is exactly the falling-factorial ratio in \(c_j\). Importantly, combine all the terms in \(P\) before estimating their absolute values.

On homogeneous polynomials use the squared norm \(\|\sum_\alpha p_\alpha X^\alpha\|^2=\sum_\alpha \alpha!|p_\alpha|^2\). Equivalently evaluate at independent standard complex Gaussian entries and take the mean squared modulus. Orthogonality of phases and \(\mathbb E|Z|^{2k}=k!\) give this equality. A linear substitution of operator norm \(s\) increases the norm in degree \(r\) by at most \(s^r\), by singular value decomposition, unitary invariance and the diagonal formula for the norm. Schur orthogonality says that the full linear map \(z\mapsto\sum_{g\in G}z_g\rho(g)\) has matrix times adjoint equal to \((n/d)I_{d^2}\). Hence its restriction to the remaining columns has operator norm at most \(\sqrt{n/d}\).

We have \(\|P\|^2=r! F\). Indeed write \(W\) for the complementary \(r\)-by-\(r\) block of \(X\). Terms using no off-diagonal entry of row 1 or column 1 combine to \((-1)^j(c_j-c_{j+1})a^{r-j}e_j(W)\) for each \(j\). Their individual squared norms before inserting coefficients are
\(\binom rj j!(r-j)!=r!\). For \(j\ge2\), terms of \(e_j(X)\) using a nonfixed index 1 have \(\binom r{j-1}(j!-(j-1)!)\) distinct monomials. After multiplication by \(a^{r-j}\), each monomial contributes norm squared \((r-j)!\), giving \(r!(j-1)\) in total. All the listed supports are disjoint.

For fixed \(u\), write \(a_g=u^*\rho(g)u\). The squared norms above dominate the sum of squared square-free coefficients of \(P(X(z))\). Also \(\sum_g |a_g|^2=n/d-f\) over the remaining letters. By the elementary symmetric mean inequality,
\[
 \sum_{|J|=r}\prod_{g\notin J}|a_g|^2
 \le\binom mr\left(\frac{n/d-f}{m}\right)^{m-r}.
\]
This inequality follows also by replacing two nonnegative inputs by their average repeatedly, which never decreases any elementary symmetric polynomial. Apply Cauchy--Schwarz to the coefficient sum indexed by \(J\), with the square-free coefficient of \(P\) on \(J\) and \((m-r)!\prod_{g\notin J}a_g\) on the complement. This bounds the absolute coefficient divided by \(m!\) by
\[
 \frac1{(m)_r}\left[(n/d)^r r! F \binom mr
          \left(\frac{n/d-f}{m}\right)^{m-r}\right]^{1/2}.
\]
The bound is uniform in \(u\). Substitution proves (1).

\subsection*{Explicit ranges and verification}

All finite numerical inequalities below have rational certificates. For comparison with any stated positive rational \(t\), the test \(B_d(n,f)<t\) is exactly
\[
 3^{3n}\left[\binom{m+r}{r}^{\!2}d^{f-n}
 \left(\frac{n-fd}{m}\right)^{m-r}
 \frac{n^r F}{(m)_r}\right]^4<t^8. \tag{2}
\]
The same test works with any upper bound for \(F\). No floating-point estimate is required.

The following are individual substitutions in (2).

\begin{center}\begin{tabular}{cccc}\toprule
\(d\) & \(n\) & \(f\) & strict upper bound\\
\midrule
3 & 27 & 3 & 1.301\\
3 & 36 & 1 & 2.118\\
3 & 39 & 1 & 1.636\\
3 & 48 & 1 & 0.710\\
3 & 72 & 1 & 0.059\\
4 & 20 & 1 & 2.234\\
4 & 24 & 1 & 1.186\\
4 & 28 & 1 & 0.589\\
\bottomrule\end{tabular}\end{center}

For degree three, \(f=3\) is available at order 27 because the center of a nontrivial 3-group has at least three elements. For \(n\ge36\) take \(f=1\), \(m=n-1\). Then
\[
 F=\frac{4m^4+16m^3+72m^2+84m+36}{9(m+2)^2(m+1)^2}\le\frac49.
\]
Indeed the numerator gap after clearing denominators is \(8m^3-20m^2-36m-20>0\) for \(m\ge4\). Also \((1-2/m)^{m-2}\) decreases, by monotonicity of \((1+2/x)^x\) for \(x>0\). It is at most \((33/35)^{33}<0.144\), while \(n^2/(n-1)_2<1.09\). Thus
\[
 L_\rho\le U(n):=0.46\binom{n+1}2 3^{-n/8}\qquad(d=3,\ n\ge36). \tag{3}
\]
This decreases from \(n=36\), and \(U(39)<1.7\).

For \(d\ge4\), the \(c_j\) decrease from 1 to 0. Hence
\[
 F\le 1+\sum_{j=2}^{d-1}(j-1)(1-j/d)^2
 =1+\frac{(d-1)^2(d-2)}{12d}\le d^2/4.
\]
At \(f=0\) this gives the envelope
\[
 R_d(n)=\frac d2\binom{n+d-1}{d-1}
 \left(\frac{3^{3/8}}{\sqrt d}\right)^n
 \sqrt{\frac{n^{d-1}}{(n)_{d-1}}}.
\]
Recall \(d\mid n\) and \(d^2<n\), hence \(n\ge d(d+1)\). For the divisibility, the central character values \(|C|\chi_\rho(g_C)/d\) of class sums are algebraic integers by the integral multiplication table of class sums. Multiply by \(\overline{\chi_\rho(g_C)}\) and sum over classes to obtain \(n/d\), a rational algebraic integer.

For fixed \(d\), \(R_d(n+1)/R_d(n)\le(1+1/d)3^{3/8}/\sqrt d<1\), since the factor under the square root decreases. For fixed \(n\) and \(n\ge(d+1)(d+2)\) set \(z=n/(d+1)\ge6\). Then
\[
 \frac{R_{d+1}(n)}{R_d(n)}
 =(1+1/d)\frac{n+d}{d}\sqrt{\frac n{n-d+1}}
       \left(\frac d{d+1}\right)^{n/2}
 \le\frac54(1+5z/4)\frac98 e^{-z/2}<1.
\]
Here \((d-1)/n\le1/6\) and the last bound decreases for \(z\ge6\). Direct substitutions as in (2) give
\[
 R_5(30)<0.99,\quad R_4(32)<1.71,\quad
 R_4(48)<0.060,\quad R_4(72)<0.00023.
\]
Thus \(d\ge4\) is covered by these decreasing envelopes apart from \(d=4\) at \(20,24,28\), already in the table. At \(20\), a degree-four summand has mass \(16/20\), and the other four dimensions of the regular representation are all linear because there is at least one linear character. The aggregate is then less than \(2.234\cdot16/20<1.79\).

For all \(n\ge72\) the ratio \(R_4(n)/U(n)\) decreases. In fact its ratio of successive values is at most \((n+4)/(n+1)\cdot\sqrt3/2<1\), and \(R_4(72)<U(72)\). Also \(nU(n)\) decreases since the successive ratio is \((n+1)(n+2)3^{-1/8}/n^2<1\). Consequently for \textbf{all} \(d\ge3\),
\[
 \begin{aligned}
 L_\rho &\le U(n)< 9/(2n) && (n\ge72),\\
 L_\rho &<2/(5n) && (n\ge96),\\
 L_\rho &<7/(250n) && (n\ge120).
 \end{aligned} \tag{4}
\]
The last two assertions use \(96U(96)<0.4\) and \(120U(120)<0.028\).

At \(n=36\) there are at least two linear characters. Indeed the number of Sylow 3-subgroups is one or four. In the first case the quotient by that subgroup is abelian of order four, and in the second the conjugation action gives a nontrivial solvable quotient inside \(S_4\). At most three irreducibles have degree three. Therefore, provided the degree-two coefficients at this order are bounded by 2 on the same scale, the aggregate is bounded by
\[
 \big(27\cdot 2.118+7\cdot2\big)/36<2.
\]
The degree-three orders below 36 other than 27 require separate arguments. These arguments do not use a high-degree estimate alone to dispose of those cases.

\subsection*{Additional observation about the two-dimensional mass}

The tensor argument of \S{}5 extends to \textbf{every} degree-two irreducible when at least one degree-two irreducible \(\rho\) has projective image \(A_4\). For any irreducible \(\eta\) of degree two,
\(\|\chi_{\rho\otimes\eta}\|^2=\langle 1+\tau,\chi_{\operatorname{End}\eta}\rangle\), where \(\tau\) is the irreducible rotation action attached to \(\rho\). Unless the traceless part of \(\operatorname{End}\eta\) equals \(\tau\) up to equivalence, the inner product is one, so \(\rho\otimes\eta\) is irreducible of degree four. In the exceptional case the rotation intertwiner in \S{}5 gives \(\eta\simeq\rho^*\otimes\lambda\) for a linear character \(\lambda\), so the tensor product has constituents of degrees one and three. In both cases there are no degree-two constituents. Tensoring the regular representation by \(\rho\) now gives \(w_{d=2}\le1/2\) without any restriction on the other projective images.
\par\endgroup
\clearpage
\hypertarget{part3}{}\section{An effective tetrahedral tail bound}\label{part3}

This argument uses the notation and the positive integral of \S{}4.2. Write \(\theta=3^{-3/8}\). For \(24\mid n\) set \(q=n/12\) and \(Q=q-1\). Then
\[
\boxed{\quad \frac{A(n)}{4\theta^n}
 \le 1+\frac1{3Q}+\frac{30}{Q^2}
           +\frac{9q}{2}(19/25)^Q
 <1.009\quad (Q\ge80).\quad}
\]
In particular \(A(n)/(2\theta^n)<2.018\) for all such \(n\ge984\). This bound concerns the tetrahedral contribution. Any other contributions to \(D(G)\) must still be accounted for. All comparisons below are elementary and need no numerical integration.

\subsection*{Coordinates and exterior estimate}

On the translated simplex take
\[
 \delta_j=\frac{2t}3\cos(\varphi+2\pi(j-1)/3),\qquad
 z=\cos(3\varphi),\qquad 0\le t\le1.
\]
Then \(S=2t^2/3,\ T=2t^3z/27,\ dA=\tfrac13\,d(t^2)\,d\varphi\).
The entire disk \(0\le t\le1/2\) lies in the simplex. The polynomials in \S{}4.2 become
\[
 P=1-3t^2+2t^3z,\qquad D_*=1+\tfrac12t^3z+\tfrac3{16}t^4.
\]
With \(L=\sqrt{P}D_*\), absorb \(P^{-1/2}\) into one power of \(L\).
For \(H=A(n)/(4\theta^n)\) one obtains
\[
 H=\frac{9q}{4\pi}\int_\Delta L^Q R\,dA,\qquad
 R=D_*(2B_0+1/(6q))
 =1+\frac1{6q}-\frac{t^2}{8}
 +\left(\frac34+\frac1{12q}\right)t^3 z
 +\left(\frac{11}{32}+\frac1{32q}\right)t^4.
\]
Indeed the derivative in \S{}4.2 gives
\(R=(11/6+1/(6q))D_*-(9/32)(4(1-p)+8s)\),
where \(p=\sum_{i<j}x_ix_j,\ s=x_1x_2x_3\).
We have \(0\le R\le3\) throughout.

At fixed \(t\), \(L\) is maximal at \(z=1\). There it equals
\[
 (1-t)\sqrt{1+2t}\,(1+t^3/2+3t^4/16).
\]
Its logarithmic derivative on \(0<t<1\) is at most
\(-3t/((1-t)(1+2t))+9t^2/4\le-8t/3+9t^2/4<0\).
At \(t=1/2\) its value is \(275/(256\sqrt2)<19/25\). Thus the part
of \(H\) with \(t\ge1/2\) is at most \((9q/2)(19/25)^Q\), by bounding
the area by that of the entire disk \(t\le1\).

\subsection*{The central disk}

Set
\[
 u=\tfrac32 Q t^2,\quad X=u t(1+2t^2),\quad
 Y=\tfrac{11}8u t^2=\frac{11u^2}{12Q},\quad
 \rho=\frac{13}{32}.
\]
Applying \(\log(1-v)\le-v-v^2/2\) to \(v=3t^2-2t^3z\in[0,1]\)
and \(\log D_*\le D_*-1\) shows
\[
 Q\log L\le -u-Y+Xz-Qt^6z^2\le-u-Y+Xz.
\]
At a zero of \(L\) use the exponentiated inequality. Further,
\(X-Y\le\rho u\), since \(t+2t^3-11t^2/8\) is increasing on
\([0,1/2]\) and takes value \(13/32\) at \(1/2\).
Write \(c=3/4+1/(12q)\le19/25\).
The quadratic and quartic terms of \(R\) sum to a nonpositive quantity
on this disk. Since \(R\ge0\), first bound \(L^Q\) as above and then
replace \(R\) by \(1+1/(6q)+ct^3 z\).

Let \(I(x)=\mathbb E e^{xz}\) for uniform \(\varphi\in[0,2\pi]\).
The central contribution is bounded by
\[
 \frac{q}{Q}\left[\left(1+\frac1{6q}\right)J+cK\right],\quad
 J=\int_0^{3Q/8} e^{-u-Y}I(X)\,du,\quad
 K=\int_0^{3Q/8} e^{-u-Y}t^3 I'(X)\,du.
\]
By symmetry, \(I'(X)=\mathbb E[z\sinh(Xz)]\le (X/2)\cosh X\)
using \(\mathbb E z^2=1/2\). With \(1+2t^2\le3/2\) and
\(e^{-Y}\cosh X\le(1+e^{\rho u})/2\), we get
\[
 cK\le \frac{c}{6Q^2}\int_0^\infty u^3e^{-u}(1+e^{\rho u})\,du
 \le \frac{19}{25Q^2}\left(1+(32/19)^4\right)<\frac7{Q^2}.
\]

\subsection*{Averaging the exponential with an explicit remainder}

Taylor's integral formula and \(\mathbb E z^4=3/8\) give
\[
 0\le I(X)-1-\frac{X^2}4
 \le \frac{X^4}{128}\,4\int_0^1(1-v)^3(1+e^{vX})\,dv.
\]
Here \(I^{(4)}(vX)=\mathbb E[z^4\cosh(vXz)]\le3(1+e^{vX})/16\).
For the quadratic approximation put \(B=u^3/(6Q)\), so that
\(X^2/4=B(1+4u/(3Q))^2\). We use the nonnegative bound
\[
 e^{-Y}(1+X^2/4)\le
 (1-Y+Y^2/2)(1+B)+B\left(\frac{8u}{3Q}+\frac{16u^2}{9Q^2}\right).
\]
Integrating this upper bound on the full half-line against \(e^{-u}du\),
using \(\int_0^\infty u^k e^{-u}du=k!\), yields
\[
 1-\frac{5}{6Q}+\frac{29}{12Q^2}+\frac{13985}{36Q^3}
 \le1-\frac5{6Q}+\frac8{Q^2}\quad(Q\ge80).
\]

For the remainder, \(e^{-Y+vX}\le e^{v\rho u}\), and
\[
 \frac{X^4}{128}
 =\frac{u^6}{288Q^2}\left(1+\frac{4u}{3Q}\right)^4
 \le\frac{u^6}{288Q^2}e^{u/15}.
\]
Consequently its contribution to \(J\) is at most
\[
 \frac{5}{2Q^2}\left(\frac{15}{14}\right)^7
 \left[1+F\left(\frac{15\rho}{14}\right)\right],\qquad
 F(h)=4\int_0^1\frac{(1-v)^3}{(1-hv)^7}\,dv
 =\frac{1-8h/5+2h^2/3}{(1-h)^3}.
\]
The substitution \(w=(1-v)/(1-hv)\) gives the last identity.
Since \(F\) is increasing on \([0,1)\), \(15\rho/14<4/9\),
\(F(4/9)<5/2\), and \((15/14)^7<13/8\), this contribution
is less than \(15/Q^2\).

Combining the estimates gives \(J\le1-5/(6Q)+23/Q^2\).
Thus the central contribution is at most
\[
 \left(1+\frac7{6Q}\right)\left(1-\frac5{6Q}+\frac{23}{Q^2}\right)
 +\left(1+\frac1Q\right)\frac7{Q^2}
 \le1+\frac1{3Q}+\frac{30}{Q^2}.
\]
The exterior bound decreases for \(Q\ge80\) and is below \(10^{-6}\)
there, since \((19/25)^{10}<1/15\). This proves the stated estimate.
\clearpage
\hypertarget{part4}{}\section{Small orders and exact trace calculations}\label{part4}

All coefficients \(b_\rho\) use the normalized trace, hence the degree-three factor \(1/3\). We use \(\theta=3^{-3/8}\) and \(L_\rho=|b_\rho|/\theta^n\), with \(n\) always the order of the original group.

\subsection*{1. Reducing the small degree-three cases}

For a degree-three irreducible let \(q_0\) count all elements acting by scalars. Then \(9q_0\le n\) by character orthogonality, and \(3\mid n,\ n>9\). Only \(n<36\) is at issue in this section. For \(q_0\ge3\), use \(f=3\) in \hyperlink{part2}{the bound for higher degrees}, (1). At \(n=27,30,33\) it gives respectively \(L_\rho<1.301,1.1,0.9\), by (2). At 27 the center ensures \(q_0\ge3\).

Suppose \(q_0=1\) or 2. In the latter case twist by \((\det\rho)^{-1}\), which kills both scalar letters since the only possible scalar matrices are \(\pm I\). Absolute trace coefficients are unchanged because a linear twist contributes a fixed unit factor to every ordering. In either case we have a faithful three-dimensional representation of a centerless quotient \(K\) of order \(n/q_0\), with each quotient element repeated \(q_0\) times. This multiset ordering is uniform by equal lift counts. The quotient order is divisible by three and strictly exceeds 9.

An abelian normal subgroup of \(K\) has one orbit of weights in this representation, of size one or three since the weight spaces are equidimensional. A single weight means scalar action and hence a trivial subgroup. In particular a normal cyclic subgroup of prime order \(p\) with \(3\nmid p-1\) is impossible, as is an abelian normal subgroup of index two. This excludes orders 15 and 33 by Sylow theory, 18 by its normal subgroup of order 9, and 30 because otherwise the Sylow 3- and 5-subgroups alone would require at least \(20+24\) nonidentity elements. Order 27 has nontrivial center.

At orders 12 and 24 there are four Sylow 3-subgroups. The conjugation action on them is transitive and its image has order divisible by 3. Otherwise the kernel of order at most six contains all four 3-subgroups. Thus its order is 12 or 24, and a kernel of order two is impossible by centerlessness. This gives \(K=A_4\) or \(S_4\), respectively. The usual signed permutation rotation representations suffice, up to linear twist. For \(A_4\) the degree three is unique by the sum of squares. For \(S_4\) one obtains the two inequivalent degree-three representations by twisting the rotation action by the sign, and they exhaust the degree-three possibilities. Irreducibility follows already by restricting to \(A_4\) and considering the three eigenlines of its normal four-group.

At 21 the group has a normal \(C_7\) and a complement of order three with nontrivial action. The weights on \(C_7\) have exponents \(a,2a,4a\) for some nonzero \(a\bmod 7\). Change generator to make \(a=1\), and choose a cyclically permuted basis using an element of order three. In summary the small cases are \(A_4\) at 12 and 24, \(S_4\) at 24 and \(C_7\rtimes C_3\) at 21. Their coefficients below all satisfy \(L_\rho<1\).

\subsection*{2. Counting a signed trace by directed circuits}

For a list of \(n\) labelled monomial matrices \(M_g\) of size three, form the entry polynomial
\[
 \mathcal P(X)=\prod_g\left(\sum_{i,j}(M_g)_{ij}X_{ij}\right)=\sum_E p_E X^E.
\]
A choice of a nonzero entry of every matrix gives one labelled directed edge per letter, from row to column. In the trace of a product these edges must form a closed walk. Thus row and column sums of \(E\) must agree. Denote them by \(r_i\) and restrict to vertices with \(r_i>0\).

Let \(\tau(E)\) count directed spanning trees toward a fixed active vertex, zero for disconnected support, one on a single vertex. For a balanced connected graph this is independent of root. With two vertices it is the multiplicity in either direction. With three it is
\(E_{10}E_{20}+E_{10}E_{21}+E_{12}E_{20}\)
for root 0. Cyclically permuting indices gives the same value by balance. The labelled orderings giving a circuit number \(n\tau(E)\prod_{r_i>0}(r_i-1)!\). Indeed fix the first edge. The last exits from the other vertices must form a tree toward the initial vertex. Order the remaining edges freely at each vertex, with the designated edge first at the root. Following these lists cannot stop away from the root by balance. If any edges remained at that time, the vertices with unused exits would be closed under the last-exit tree by balance of unused edges, contradicting exhaustion at the root. This proves the needed version of the \href{https://mathworld.wolfram.com/BESTTheorem.html}{BEST theorem}, also for labelled parallel edges and loops. Consequently
\[
 b=\frac1{3(n-1)!}\sum_{E\ \mathrm{balanced}}
     p_E\,\tau(E)\prod_{r_i>0}(r_i-1)!. \tag{1}
\]

For the tetrahedral group the three permutation patterns are the three cyclic shifts. In each block of rows the four signs of product one yield
\[
 F(X,Y,Z)=X^4+Y^4+Z^4-2(X^2Y^2+X^2Z^2+Y^2Z^2).
\]
Use \(F^{n/12}\) separately on the three disjoint patterns. For \(S_4\) use \(F\) on all six patterns, since multiplying each of four linear forms by \(-1\) does not change the polynomial. For order 21 instead use on each cyclic shift
\[
 \prod_{j=0}^6(\zeta^j X+\zeta^{2j}Y+\zeta^{4j}Z),
 \qquad \zeta=e^{2\pi i/7}.
\]
The coefficients are rational integers by Galois invariance. In the cyclic cases the two off-diagonal patterns have equal total sizes. Balance forces the net flows on all three sides of the triangle to be equal, and their sum is zero. Thus opposite multiplicities coincide. With undirected edge counts \(x,y,z\), the tree count is \(xy+yz+zx\) on three active vertices. If only one edge is used, both endpoints must be active and the third vertex must have no loops for the support to be connected. This two-vertex term is essential.

The circuit program (\texttt{circuits.py}) gives exact results (\texttt{circuits.txt}), in particular
\[
 b_{A_4,12}=1/225,\quad b_{A_4,24}=29/8933925,\quad
 b_{S_4,24}=4/1120314195,\quad b_{21}=3107/76744800.
\]
Here these are signed values for the chosen models. Only their absolute values are needed for the reductions. The \(A_4\) computation also gives \(W(n)=|b_{A_4,n}|\) in Section 6 for the orders \(24,48,\ldots,192\).

\textbf{Independent check.} For a balanced \(E\), the coefficient of \(X^E\) in the complete homogeneous function of the matrix eigenvalues is \(\prod_i r_i!/\prod_{ij} E_{ij}!\) by the complex sphere formula in \S{}2. In the formula for \(\operatorname{tr}(X^n)\), differentiating with labelled entries restores the factor \(\prod E_{ij}!\). For \(e_j(X)h_{n-j}(X)\), subtracting a principal minor first results in a determinant of entry multiplicities. The resulting replacement for \(n\tau(E)\prod_{r_i>0}(r_i-1)!\) is
\[
 \sum_{J\subseteq\{0,1,2\},\ |J|\le2}
 (3-|J|)(-1)^{|J|}\det(E_{J,J})\prod_i(r_i-\mathbf1_{i\in J})!,
\]
omitting terms with negative factorials. The second implementation (\texttt{cross.py}) uses this formula and a different expansion of the block coefficients. It agrees on every line, including the two-vertex contributions.

\subsection*{3. Exact integrals at the finite list of orders}

For the uniform sphere in Section 4 let the squared coordinates be \(x,y,z\), and put
\(s=xyz,\ p=xy+yz+zx,\ M=(1-p)^2+4s,\ J=4(1-p)+8s\).
Then \(q=n/12\) is even at the orders under consideration, and \S{}4  gives
\[
 \frac{A(n)}{2\theta^n}=\frac{3^{9q/2}}{2\cdot16^q}
 \mathbb E\left[s^{q/2} M^{q-1}\big((1+11q)M-qJ\big)\right].
\]
All expectations are exact rational numbers. For \(T_{ab}=\mathbb E s^a p^b\), \(d=3a+2b>0\), the recurrence used is
\[
 d(2d+1)T_{ab}
 =a(2a-1)T_{a-1,b+1}+2b(b+4a)T_{a,b-1}
       +6b(b-1)T_{a+1,b-2}.
\]
Start with \(T_{00}=1\) and set negative-index terms to zero. To prove it, apply
\(\sum_i (x_i\partial_{ii}+\tfrac12\partial_i)\) to the homogeneous polynomial \(s^ap^b\) and use \(x+y+z=1\) after differentiation. Its average is \(d(d+1/2)T_{ab}\), as follows termwise from the Dirichlet moment formula. Every index on the right decreases weighted degree.

The recurrence implementation (\texttt{tetra.py}) expands \(M\) binomially. The second implementation (\texttt{cross.py}) conditions on \(z\) and \(x/(x+y)\), independent beta variables of parameters \((1/2,1)\) and \((1/2,1/2)\). It computes
\[
 T_{ab}=\sum_{j=0}^b\binom bj
 \frac{\binom{2a+2j}{a+j}}{16^{a+j}}
 \frac{2^{2a+b+j}(2a+b+j)!(2a+2b-2j-1)!!}{(6a+4b+1)!!}
\]
by expanding \(p=xy+z(x+y)\). This checks every one of the 40 fractions (\texttt{tetra.txt}). See cross-check output (\texttt{cross.txt}) and exact comparison code (\texttt{compare.py}). The latter makes all radical comparisons by taking eighth powers, and all decimal comparisons with rational numbers.
\clearpage
\hypertarget{part5}{}\section{Orders divisible by eight and prime to three}\label{part5}

Use the notation of Sections 1--6, \hyperlink{part1}{the degree-two estimates} and \hyperlink{part2}{the higher-degree estimates}. Put \(h=|G'|\), \(b=v_2(n)\), \(\theta=3^{-3/8}\) and
\[
 c=1-2^{-m(b)},\qquad
 m(6)=3,\qquad m(b)=\lfloor(b-1)/2\rfloor\quad(b\ne6).
\]

\textbf{Theorem.} Suppose \(8\mid n,\ 3\nmid n\). For every such \(n\ne16\) one has
\[
 D_{\max}(n)=cV(n)
\]
with equality precisely when \(h=2^{m(b)}\) and every nonlinear irreducible is of type \(\mathcal V\) (degree two, projective image \(V_4\)). At \(n=16\) the exact maximum is instead
\[
 D_{\max}(16)=\frac{47}{36036},\qquad
 3^6D_{\max}(16)=\frac{3807}{4004}.
\]
Equality there is equivalent to \(h=4\). The three groups are the dihedral, generalized quaternion and semidihedral groups of order 16.

\subsection*{Uniform bounds from order 32 on}

Write \(T(n)=\theta^{-n}V(n)\), and \(t=n/8\). The double factorial formula in Section 4 gives \(T(8)=9/5\) and
\[
 \frac{T(8(t+1))}{T(8t)}
 =\frac{27(2t+1)^3}{(6t+1)(6t+3)(6t+5)}>1,
\]
so \(T(n)\ge9/5\).

For \(n\ge32\) every nonlinear irreducible outside \(\mathcal V\) satisfies
\[
 L_\rho:=\theta^{-n}|b_\rho|<
 \begin{cases}3/4,& n=32,\\3/5,& n\ge40.\end{cases}
 \tag{1}
\]
Indeed \(d\mid n\) excludes \(d=3\). For \(d\ge4\) at \(n=32\) necessarily \(d=4\), and (1) of the higher-degree estimates with \(f=1\) gives \(B_4(32,1)<7/25\). For a direct rational check use \(m=31,\ r=3\) and \((c_0,c_1,c_2,c_3,c_4)=(1,93/136,155/374,4495/23936,0)\) in that formula. For \(n\ge40\) the decreasing envelopes there give \(L_\rho\le R_4(40)<17/50\), since \(R_4(40)^2=4\binom{43}3^2(3^{30}/4^{40})40^2/(39\cdot38)\).

For \(d=2\) the only remaining projective groups are dihedral of order \(2m\) with \(m\ge4\), since \(3\nmid n\). Odd \(q=n/(2m)\) gives zero. For even \(q\) write \(p=n/4\ge8\). In the argument of Appendix B.1 we may improve
\[
 \binom q{q/2}/2\le \tfrac34\,2^{(p-4)/2}.
\]
For \(q\ge4\) start the binomial comparison at \(q=4\), where \(\binom42/2=3\), then use \(q\le p/2\). At \(q=2\) the estimate holds because \(p\ge8\). Thus
\[
 L_\rho\le \tfrac34\frac{5913}{5005}\frac p4(4/5)^{p-4},
\]
which is decreasing from \(p=8\), below \(3/4\) at \(8\), and below \(3/5\) from \(10\) on. This proves (1).

\subsection*{Comparing the available masses}

Let \(w=w_V\), and let \(\ell\) be the relevant bound in (1). Fourier inversion gives
\[
 \theta^{-n}D(G)\le wT(n)+(1-w)\ell.
 \tag{2}
\]
If every nonlinear irreducible is of type \(\mathcal V\), one has the exact value \(wT(n)\) on the left by evaluation at the identity when \(w>0\), and trivially when \(w=0\). The \S{}6.2 mass argument gives \(w\le c\) at every order in question, with the stated equality conditions and constructions. The original size threshold enters only when comparing smaller masses with the other Fourier contributions. Thus it remains to show strict inequality in (2) relative to \(cT(n)\) when some other nonlinear type is present.

Recall the notation of \S{}6.2. Put \(H=G'\), \(U=G/(G^2H)\), \(r=\dim_{\mathbb F_2}U\), \(k=\dim_{\mathbb F_2} H/(H^2[G,H])\). Then
\[
 w\le (2^k-1)/h,\quad k\le\binom r2,\quad r+v_2(h)\le b.
\]
If \(H\) is central elementary abelian and another nonlinear type occurs, a form of rank at least four occurs. Indeed the irreducibles over each scalar character of \(H\) have degree \(2^{\operatorname{rank}/2}\) by the proof 's Klein four-group mass lemma. Then \(r\ge4,\ k\ge1,\ h=2^k\) and \(w\le3/4-2^{-k}\) by the Pfaffian argument there. If \(H\) fails to be central elementary abelian, then \(h/2^k\ge2\), so \(w<1/2\).

\par\textcolor{teal}{\textbullet}\quad For \(b=3,4\) the central elementary case just described is impossible. In fact \(w\le1/4\). We can assume \(k>0\), in which case \(r\ge2\). If \(k\ge2\), then \(r\ge3\) and \(b\ge5\), impossible. Hence \(k=1\) and \(h\ge4\). Here \(n\ge40\), so \(\ell=3/5\le T(n)/3\), strictly smaller since \(n>8\). Formula (2) gives strict inequality against \(T(n)/2=cT(n)\).
\par\textcolor{teal}{\textbullet}\quad For \(b=5\) one has \(w\le1/2\), because in the central elementary case \(r\ge4\) forces \(k\le1\), giving \(w\le1/4\). Thus \(c=3/4\) suffices by \(\ell<T(n)/2\).
\par\textcolor{teal}{\textbullet}\quad For \(b\ge6\) one has \(w\le3/4\) and \(c\ge7/8\). Again \(\ell<T(n)/2\) gives strict inequality.

This proves the theorem from order 32 onwards.

\subsection*{The two small orders}

At orders 8 and 16 the nonlinear irreducibles all have degree two by divisibility and the sum of squares. At 8 the only possible projective image is \(V_4\), since the dihedral group of order 8 contains \(V_4\) and would require even \(q\). The evenness follows from anticommuting lifts of perpendicular half-turns, which force \(-I\) in the matrix image. Thus the exact pure-\(\mathcal V\) argument proves the result at order 8.

At order 16 the same reasoning excludes the dihedral projective group of order 16. Write \(D_8\) for the dihedral group of order 8. The only non-\(\mathcal V\) possibility is projective \(D_8\) with \(q=2\). For such a \(\rho\) the preimage of the scalars has order two and maps onto \(\{I,-I\}\), so \(\rho\) is faithful. Lifts \(a,b_0\) of a generating rotation and horizontal half-turn can be chosen in a basis where \(a\) is diagonal with eigenvalue ratio \(i\) and \(b_0\) interchanges the eigenlines. Their commutator has matrix \(\operatorname{diag}(i,-i)\) of order four. Hence \(h\ge4\). Since the number \(16/h\) of linear characters is positive and divisible by four by the sum of squares, \(h=4\).

Conversely, if \(h=4\), there are three degree-two irreducibles and their total mass is \(3/4\). The unconditional  bound on \(w\) is \(1/2\), so some projective \(D_8\) occurs. Fix one such \(\rho\). Its endomorphism representation has two linear constituents (the scalars and the traceless diagonal line) and one irreducible plane (the two off-diagonal lines are interchanged and have distinct weights under \(a\)). Therefore exactly two linear characters stabilize \(\rho\) by twisting. Its orbit gives two projective \(D_8\) irreducibles, and each orbit of this type has size two. Thus the third irreducible has type \(\mathcal V\).

Here \(C=H\) since \(h\) is even. The two twists have the same \(b_\rho\) since linear characters are trivial on \(H\). It is real because \(\rho(H)\) is generated by \(\operatorname{diag}(i,-i)\). At the element \(z\in H\) mapping to \(-I\) the \(\mathcal V\) irreducible acts trivially, since \(z\) is a square in \(H\) and this representation sends \(H\) into \(\{\pm I\}\). Choosing either \(1\) or \(z\) attains the triangle bound with all contributions aligned. The formula of Appendix B.1 gives \(|b_\rho|=59/45045\) at \(m=4,q=2\), while \(V(16)=1/385\). Thus
\[
 D(G)=\tfrac14 V(16)+\tfrac12\frac{59}{45045}
 =\frac{47}{36036}>\frac1{770}=\tfrac12 V(16).
\]
All groups with \(h\ne4\) have only type \(\mathcal V\) among nonlinear irreducibles and satisfy the smaller bound.

Finally, \(a^2\) projects to the central rotation of order two, so it equals one of the two lifts \(\pm\operatorname{diag}(i,-i)\). Hence \(a\) has order eight and \(a^4=z\). The elements \(a,b_0\) generate \(G\), as they generate its projective quotient and contain \(z\) in their subgroup. One has \(b_0^2\in\{1,a^4\}\) and \(b_0ab_0^{-1}=a^j\) with \(j=-1\) or \(3\). When \(j=3\), replacing \(b_0\) by \(ab_0\) toggles the square and allows \(b_0^2=1\). These give respectively the standard presentations of the dihedral and generalized quaternion groups for \(j=-1\), and the semidihedral group for \(j=3\). Each has derived group \(\langle a^2\rangle\) of order four. The three types are distinguished by their numbers of involutions, respectively \(9,1,5\).
\clearpage
\hypertarget{part6}{}\section{Expansion to all orders}\label{part6}

This appendix concerns only \(D_{\max}(n)=\max_{|G|=n}\max_{y\in C}|\Pr(Y=y)-1/|G'||\) for the uniform random ordering of the entire group. Put \(\theta=3^{-3/8}\). For every fixed integer \(J\ge0\) and \(24\mid n\) we obtain
\[
 \theta^{-n}D_{\max}(n)=\sum_{j=0}^J c_j n^{-j}+O_J(n^{-J-1}).
\]
In particular, through order four the answer is
\[
 \boxed{2+\frac6n-\frac{276}{n^2}-\frac{25992}{n^3}
                 -\frac{467280}{n^4}+O(n^{-5}).}
\]

The only input about maximizers needed here is the sufficiently large order assertion in Theorem~\ref{th:fixed}. The \hyperlink{part0}{finite-order proof} removes its threshold. The term \(3W(n)/(8\theta^n)\) is exponentially small by the degree-three estimate, so we only need \(A(n)/(2\theta^n)\). This is a nondegenerate Laplace integral, a setting covered in general by \href{https://arxiv.org/pdf/0810.1700\#page=3}{Kirwin, Theorem 1.1}. The following one-variable coefficient extraction includes the uniform remainder argument for this particular integral.

\subsection*{A radial inverse}

Use the polar coordinates and polynomials of the \hyperlink{part3}{tail estimate}. In particular, \(q=n/12\), \(z=\cos(3\varphi)\), and
\[
 P=1-3t^2+2zt^3,\quad D_*=1+zt^3/2+3t^4/16,\quad L=\sqrt P D_*,
 \quad R_0=1-t^2/8+3zt^3/4+11t^4/32.
\]
The amplitude there is \(R_0+D_*/(6q)\). Define near zero
\[
 h=-\frac{\log L}{t^2},\qquad
 g_0=\frac{R_0}{L},\qquad g_1=\frac{1}{6\sqrt P}.
\]
The singularity at zero is removable and \(h(0,z)=3/2\). The notation \(\langle\cdot\rangle\) means angular averaging, so \(\langle z^{2i}\rangle=\binom{2i}{i}4^{-i}\) and all odd powers average to zero.

Since \(dA=(2/3)t\,dt\,d\varphi\), the central disk contributes
\[
 6q\left\langle\int_0^\delta e^{-qt^2h}\, t(g_0+q^{-1}g_1)\,dt\right\rangle
\]
to \(A(n)/(2\theta^n)\) for any sufficiently small fixed \(\delta>0\). The part outside is \(O(q\eta^{q-1})\) for some \(\eta<1\), by the monotone maximum of \(L(t,z)\) at \(z=1\) and the bounded amplitude before dividing by \(L\).

Set \(w=t\sqrt{h(t,z)}\) with positive square root, and let \(T(w,z)\) be the inverse in the first variable. As \(z\) varies in \([-1,1]\), the functions are analytic on a common neighborhood of \(t=0\) with real derivative of \(w\) bounded below by a positive constant there. This follows from continuity, compactness, and \(w'(0)=\sqrt{3/2}\). One may choose \(\delta\) uniformly and restrict to \(0\le w\le w_0\) with \(0<w_0<\min_z w(\delta,z)\), at exponentially small cost. Derivatives of every fixed order of \(T\) on this smaller interval are uniformly bounded by implicit differentiation.

For \(i=0,1\) let \(F_i(w,z)=Tg_i(T,z)\partial_w T\). By the substitution in a small contour integral around zero,
\[
 [w^{2j+1}]F_i
 =\operatorname{Res}_{t=0}\frac{t g_i(t,z)\,dt}{(t\sqrt{h(t,z)})^{2j+2}}
 =[t^{2j}]g_i h^{-j-1}.
\]
As \(g_i,h\) are invariant under \((t,z)\mapsto(-t,-z)\), the angular average of \(F_i\) is odd in \(w\). Taylor's formula through degree \(2J+2\) therefore leaves an error \(O_J(w^{2J+3})\) uniformly after averaging. Its integral against \(6q e^{-qw^2}\) is \(O_J(q^{-J-1})\). Extending each polynomial integral to infinity costs exponentially little. Using
\(\int_0^\infty e^{-qw^2}w^{2j+1}\,dw=j!/(2q^{j+1})\) gives the result.

\subsection*{Coefficient rule and exact checks}

Put \(M_{i,-1}=0\) and
\[
 M_{i,j}=j!\left\langle[t^{2j}]g_i h^{-j-1}\right\rangle,\qquad
 \boxed{c_j=3\cdot12^j(M_{0,j}+M_{1,j-1}).}
\]
For fixed \(J\) all computations take place in \(\mathbb Q[z][t]/(t^{2J+1})\) after first computing the logarithm through degree \(2J+2\). With \(H=h^{-1}\), start at \(H_0=2/3\) and take \(H_k=-(2/3)\sum_{a=1}^k h_aH_{k-a}\). Starting with 1, multiply by \(H\) once per row to get \(h^{-j-1}\). This gives a recursion of arbitrary finite length.

\begin{center}\begin{tabular}{cccc}\toprule
\(j\) & \(M_{0,j}\) & \(M_{1,j}\) & \(c_j\)\\
\midrule
0 & \(2/3\) & \(1/9\) & 2\\
1 & \(1/18\) & \(1/54\) & 6\\
2 & \(-71/108\) & \(-17/108\) & \ensuremath{-}276\\
3 & \(-1049/216\) & \(-199/216\) & \ensuremath{-}25992\\
4 & \(-949/144\) & \(-973/3888\) & \ensuremath{-}467280\\
\bottomrule\end{tabular}\end{center}

For a short independent check of \(c_2\), the requisite series are
\[
\begin{aligned}
 h&=\tfrac32-\tfrac32zt+\tfrac{33}{16}t^2-3zt^3+
       (\tfrac92+\tfrac98 z^2)t^4+O(t^5),\\
 g_0&=1+\tfrac{11}8t^2-\tfrac34zt^3+\tfrac{107}{32}t^4+O(t^5),\\
 g_1&=\tfrac16+\tfrac14t^2+O(t^3).
\end{aligned}
\]
Inserting \(\langle z^2\rangle=1/2\) and \(\langle z^4\rangle=3/8\) gives \(c_2=432(-71/108+1/54)=-276\). The rational series program (\texttt{expansion.py}) gives rows through \(j=8\) (\texttt{expansion.txt}). The all-orders conclusion is an asymptotic expansion for each fixed truncation, with no convergence claim for the infinite series.

\section*{Reproducing the finite computations}
The TeX source contains five Python 3.12 programs as comments after
\verb|\end{document}|. For each named block, remove the leading
percent sign and space on each code line and save it under the indicated
name. In an empty directory run \texttt{tetra.py}, \texttt{circuits.py},
\texttt{compare.py}, \texttt{cross.py} and \texttt{expansion.py} in this order,
redirecting standard output to the corresponding \texttt{.txt} file.
Use ordinary Python with assertions enabled. The programs use only the
standard library. The last two provide cross-checks and higher coefficients.
\section*{Use of artificial intelligence}
This paper was produced using OpenAI language models in Codex.
The models developed the proof arguments and the extremal analysis,
searched and compared sources, wrote the verification programs, and
drafted and revised the manuscript. Separate AI agents checked the
arguments. These checks are internal. The manuscript has not undergone human peer review.
OpenAI models in Codex also developed the accompanying Lean formalization.

\section*{Scope of the Lean verification}
The companion Lean~4 project starts with the uniform distribution on bijections
from the positions to the elements of the group. It proves the sharp global
bound for $D(G)$ with the rational constant in Appendix~\ref{part0},
classifies the equality cases by the four explicit group constructions,
and proves uniqueness of the maximizing point in each case.
It also proves the strict bound for orders other than $144$.
The entry point is \texttt{WGIcosahedralComplete.lean} in the companion project.
The six finite computations that previously used native evaluation now
have proofs checked by the Lean kernel. Integer tables are supplied as
certificates. Lean verifies their defining recurrences or finite sums.
The certificate generator is outside the trusted proof.
The global theorem depends only on propositional extensionality,
classical choice and quotient soundness.
See \texttt{KernelAudit.lean} for the statements and their axiom reports.
The formalization does not claim to verify the full fixed-order formulas,
the asymptotic expansion, or every intermediate argument in this paper.

\end{document}